\documentclass[12pt,oneside,openany]{book}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,microtype,xcolor,fancyhdr}
\usepackage[paperwidth=6.3in,paperheight=9.3in,margin=.84in,headheight=16pt,headsep=16pt,footskip=30pt]{geometry}
\definecolor{deep}{RGB}{10,62,70}
\definecolor{teal}{RGB}{0,90,95}
\usepackage[colorlinks=true,linkcolor=deep,citecolor=teal,urlcolor=teal,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Computing bounds for p-adic closures of rational points},pdfauthor={David Ganz (contributor)}}
\setlist{leftmargin=*,itemsep=2pt,topsep=5pt}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}[chapter]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Cp}{\mathbb C_p}
\newcommand{\Qb}{\overline{\mathbb Q}}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Ga}{\mathbb G_a}
\newcommand{\A}{\mathcal A}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\nr}{\operatorname{ncrk}}
\newcommand{\sr}{\operatorname{grk}}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\nL}{\mathrm{L}}
\newcommand{\nH}{\mathrm{H}}
\newcommand{\nR}{\mathrm{R}}
\newcommand{\MP}[2]{\href{https://github.com/Dugongue/MathProofs/tree/c38f9b853996f23d3a3a4b898a75c68823d11fea/#1}{#2}}
\title{\color{deep}\bfseries Computing bounds for $p$-adic closures\\ of rational points}
\author{David Ganz\quad{\small\textit{Contributor}}}
\date{12 December 2026}
\begin{document}
\hypersetup{pageanchor=false}
\maketitle
\hypersetup{pageanchor=true}
\frontmatter
\thispagestyle{plain}
\section*{Abstract}
Poonen's algebraic bound for the dimension of a $p$-adic closure is
computable for every commutative group scheme of finite type over
$\Q$. We give a terminating verification on true instances of equality.
The proof replaces the minimization over algebraic subgroups by a
matrix space obtained from one cyclic Zariski closure. The generic
rank of that space gives a second computable bound. For commutative affine groups the
algebraic bound is at most twice the actual analytic dimension,
unconditionally, and the factor two is optimal. We prove this using
Waldschmidt--Masser and the exterior-power examples of Derksen and
Makam. We also give a single-place bound over number fields and
determine its simultaneous Frobenius distribution. Assuming the
specified independence of $p$-adic logarithms, we obtain exact
dimensions for affine groups, a sparse equivalence with symbolic
determinant testing, and a sharp triangular bound for the finite rank
of rational points in simultaneous closures. We also treat
two-coordinate generators by graph algorithms, describe mixed
real and finite closures, and decide scheduled visits for
multiplicative data of rank at most one at each place.
\par
\smallskip
\noindent{\small\textbf{MSC 2020.} 11G99, 11J86, 14L10, 15A03, 68Q17.\\
\textbf{Keywords.} $p$-adic logarithms, algebraic groups, noncommutative rank,
symbolic determinants, Frobenius.}

\medskip
\noindent{\footnotesize\textbf{Disclosure.} AI-generated mathematical text.
The contributor is identified for provenance. No human verification
or priority claim is asserted. Conditional results identify their
external inputs explicitly.}
\clearpage
\tableofcontents
\mainmatter

\chapter{Three dimensions from one algebraic group}

Let $G$ be a commutative group scheme of finite type over $\Q$.
Write $g=(g_1,\ldots,g_m)\in G^m(\Q)$ and let $\Gamma$ be the subgroup
generated by the entries of $g$. We use additive notation except
for multiplicative groups. At a rational prime $p$ suppose that each
generator lies in a compact subgroup of $G(\Q_p)$. Commutativity
puts the whole group in a single compact subgroup. Put
\[
 a_p=\dim_{\Q_p}\overline{\Gamma},\qquad
 b=\min_{H\le G}\big(\dim H+\rank_\Z\Gamma-
                          \rank_\Z(\Gamma\cap H)\big).
\]
Here $a_p$ is analytic dimension, $H$ runs over algebraic subgroups
defined over $\Q$, and the intersection uses rational points.
The minimum is Poonen's $d(\Gamma)$ \cite{poo}. Passage from $H$ to
its identity component does not change the expression.

The following construction yields a third dimension. Take
\[
 J=\left(\overline{\Z g}^{\,\mathrm{Zar}}\right)^0\subseteq G^m.
\]
This is the connected part of the closure of the orbit of the
\emph{tuple} under simultaneous integer multiplication. A vector
of $\Lie J$ is a list of $m$ vectors in $\Lie G$. Regard them as
columns of a matrix and denote the resulting rational matrix space
by $\A$. Write $\rho=\sr\A$ for the generic rank, the rank of
$\sum_i X_i A_i$ over the rational function field in independent
indeterminates, where $(A_i)$ is a basis. The zero space has rank
zero.

\begin{thm}\label{th:main}
There are algorithms with the following guarantees.
\begin{enumerate}
\item From equations for $G$, the group operations and the rational
points $g_j$, compute $\A$, $\rho$, $b$, and a minimizing rational
subspace in the formula
\begin{equation}\label{eq:min}
 b=\min_{U\le\Q^m}
          \big(m-\dim U+\dim \A U\big),
 \qquad \A U=\sum_{A\in\A} A U.
\end{equation}
No choice of $p$ is needed.
\item At every prime with the stated compactness property,
$a_p\le\rho\le b$. There is a procedure certifying $a_p=b$
that terminates on every true instance. The analogous assertion
holds for $a_p=\rho$. If $\dim J\le2$, then $a_p=\rho$.
\item For a split torus, $b\le2a_p$.
Corollary~\ref{cor:affine} extends this inequality to all
commutative affine groups over $\Q$. No smaller universal factor
works, even when each example must work at all primes outside its
finite support.
\end{enumerate}
\end{thm}

The first two assertions answer Questions 6.1 and 6.2 of
\cite{poo}. Theorem~\ref{th:avg} also computes the corresponding
algebraic minimum over any number field. Verification on true instances is a semidecision
procedure. The algorithm does not purport to settle every equality
test on general commutative groups. The last assertion gives a
quantitative answer to a question suggested by the failure of
equality. Over number fields we obtain a bound for any
selected completion, as asked in Question 6.3.
We give exact results when the relevant logarithms satisfy the
independence assumptions below.

\section{Earlier work and the role of the estimates}

There are already counterexamples to the general equality proposed
in Question 3.3 of \cite{poo}. In particular Waldschmidt
\cite[\S7.3]{wald} gives an elliptic-curve example with
$a_p=2$, $b=3$, and points to an earlier torus construction of
Langevin. We include a skew-symmetric torus calculation to illustrate
the two matrix ranks. It is the first member of a family built from
Derksen and Makam's matrix spaces \cite[Theorem~1.15]{dm}.
The structural rank of matrices of logarithms, including Roy's
connection with algebraic independence, is treated by Dasgupta
\cite[\S4]{das}. In the case of a split torus $\rho$ is precisely
this structural rank. Formula~\eqref{eq:min} is the subspace
description of noncommutative rank. Thus a transcendence theorem
identifying the analytic and structural ranks would still leave a
gap between structural rank and Poonen's minimum.

Poonen's Corollary~5.3 concerns the group of global units in a
restriction of scalars of $\Gm$. For those data he proves that
$b$ is the ordinary unit rank. The counterexamples for general
subgroups have no implication against Leopoldt's conjecture.
The sharp bound below uses a theorem about \emph{actual} logarithms,
rather than substituting a generic matrix in the denominator.

\section{Conditional statements}

Normalize $\log_p$ by $\log_p p=0$ and fix an embedding of
$\Qb$ in $\Cp$, the completion of an algebraic closure of $\Q_p$.
We distinguish three inputs for the finite places.
\begin{description}[leftmargin=3.6em,labelwidth=3.1em,labelsep=.5em]
\item[$(\nL_p)$] A finite list of logarithms of nonzero algebraic
numbers linearly independent over $\Q$ is algebraically independent
over $\Qb$.
\item[$(\nH_p)$] No nonzero rational homogeneous polynomial
vanishes on the logarithms of a finite list of distinct rational
primes other than $p$.
\item[$(\nR)$] For each number field under consideration the
nontrivial zeros of its Dedekind zeta function have real part $1/2$.
\end{description}
The first is the logarithm assertion in the December manuscript
\cite[Theorem~1.1]{oailog}. It implies $(\nH_p)$ since any
multiplicative relation modulo roots of unity among the specified
rational primes is trivial. The last is the assertion in
\cite[Theorem~1.1]{oaierh}. We use these statements as explicit
hypotheses and make no assessment of their proofs. Theorem~\ref{th:main}
uses none of them. The locations of the dependencies are as follows.

\begin{center}\small
\begin{tabular}{@{}p{.63\linewidth}p{.30\linewidth}@{}}
\toprule
Conclusion & Additional input\\
\midrule
Affine groups at selected places, exact rank
 & $(\nL_p)$\\
Distribution of the computable rank bounds
 & None\\
Small representatives of the distribution
 & $(\nR)$\\
Split-torus equality and determinant testing
 & $(\nH_p)$\\
Rational points in simultaneous finite closures
 & $(\nH_p)$ at the selected primes\\
Effective mixed real and finite rank
 & $(\nH_p)$ and $(\nH_\infty)$\\
\bottomrule
\end{tabular}
\end{center}

\chapter{The tangent space of a cyclic closure}
\label{sec:tangent}

We first work over any number field $K$, taking the minimum over
$K$-subgroups. The groups are smooth by characteristic zero. For
$u\in\Z^m$ let
\[
 f_u:G^m\longrightarrow G,\qquad
 (h_j)\longmapsto\sum_j u_j h_j .
\]
An algebraic group homomorphism has closed image and is smooth
onto its image in characteristic zero. It follows that $f_u(J)$
is the identity component of the cyclic closure of $f_u(g)$.
Indeed the image of the full cyclic closure is the closure of
the image, and the connected image has finite index there.
The tangent map on $\Lie J$ has image $\A u$.

For a rational exponent subspace $U\le\Q^m$ choose a rational
basis consisting of integral vectors $u_i$. Let $H_U$ be the sum
of the connected subgroups $f_{u_i}(J)$. Its tangent space is
the $K$-span of all the images just described. Every $f_{u_i}(g)$
has a nonzero multiple in $H_U$. Conversely for any $H$ put
\[
 U_H=\operatorname{span}_{\Q}\{u\in\Z^m:f_u(g)\in H\}.
\]
The tangent images belonging to $U_H$ lie in $\Lie H$. The
kernel of $\Z^m\to\Gamma$ contributes equally to the two ranks
in the definition of $b$, so their difference equals
$m-\dim_\Q U_H$. Substitution of $H_U$ and $U_H$ in the two
directions proves \eqref{eq:min} over $\Q$. Over $K$ the resulting
formula uses rational exponent spaces and the dimension over $K$
of the image span. In particular, allowing redundant generators
causes no change in the minimum.

\section{Computing the minimum over the rationals}

For this step let $\A$ be a rational space of $n$ by $m$ matrices.
The integer in \eqref{eq:min} is denoted by $\nr\A$. Write
$\delta(U)=\dim U-\dim\A U$.
The function $\delta$ is supermodular, since $\A$ preserves sums
and $\A(U\cap V)\subseteq\A U\cap\A V$. Thus sums and intersections
of maximizing spaces are maximizing. There is a unique largest
maximizer. Over $\Qb$ this largest maximizer is Galois invariant.
Its unique reduced echelon matrix, in fixed coordinates, therefore
has rational entries. In particular the optimum over $\Qb$ is the
rational optimum.

For each dimension $e$ and each proposed image bound $f$, use an
$m$ by $e$ variable matrix $D$ of rank $e$ and impose
\[
        \rank[\,A_1D\ \cdots\ A_sD\,]\le f.
\]
The full-rank requirement is a finite disjunction of nonvanishing
conditions, each of which can use a reciprocal variable. Polynomial
elimination over $\Qb$ tests each possibility. After finding the
optimum and the largest dimension attaining it one can enumerate
rational bases until the required one is found. This argument
uses descent for rational matrices. For matrices over a number field with a rationality constraint
on $U$, Chapter~\ref{ch:avg} will first average the image
dimensions over conjugate spaces.

\begin{lem}[Square restriction]\label{lem:square}
If $\nr\A=b>0$ then there are $b$ rows and $b$ columns on which
the restricted matrix space has noncommutative rank $b$.
\end{lem}
\begin{proof}
For a largest maximizing $U_*$ one has
$\dim\A U_*=b-m+\dim U_*\le b$.
If $n>b$, some coordinate axis is outside $\A U_*$. Project away
that axis. No maximizing space loses image dimension because each
lies in $U_*$. Every other space can lose at most one, so the
maximum defect stays the same. Repeat to obtain $b$ rows.

The subspace formula is invariant under transpose. In fact it
is the minimum of $(m-\dim U)+(n-\dim V)$ over pairs satisfying
$V^{\mathsf T}\A U=0$, with $V$ a space of column vectors in
$\Q^n$. For fixed $U$ the largest $V$ is the annihilator of
$\A U$. Now apply the row argument to the transpose.
\end{proof}

\section{Analytic dimension}

At a compact place, the logarithms of the generators span the
Lie algebra of the analytic closure over $\Q_p$ in the case
$K=\Q$. To see this, pass to a common multiple in a logarithm
chart about the identity. Multiples exist since the local closure
is compact and a sufficiently small open subgroup has finite
index in it after intersection. Restricted to this subgroup the
logarithm identifies the group with an additive lattice. There the
closure of an integral span is the $\Z_p$-span. Passing to a
positive multiple changes the generated group by finite index,
hence preserves dimension \cite[\S1]{poo}.

Take the multiple large enough also to put the tuple in $J$. The
matrix of the logarithms then lies in $\A\otimes\Q_p$ by
functoriality. Its rank is bounded by $\rho$. For any matrix $M$
in a scalar extension of $\A$ and any rational $U$, the dimension
of $M U$ is at most $\dim\A U$, and the remaining part of the
domain adds at most $m-\dim U$. This proves $a_p\le\rho\le b$.

There is an additional useful consequence of the $p$-adic analytic
subgroup theorem \cite[Theorem~2.2]{fp}. Work also over a number
field embedded in $\Cp$ and take the logarithm of a sufficiently
divisible multiple of the tuple. If $J$ is nontrivial, its
coordinates in an algebraic basis of $\Lie J$ are linearly
independent over $\Qb$. Indeed the multiple still generates a
Zariski-dense cyclic subgroup of $J$. Its logarithm is nonzero by
injectivity on the small subgroup. If it lay in a proper algebraic
linear subspace of $\Lie J$, the cited theorem would put the
point in an algebraic subgroup with tangent space in that
subspace, contradicting density. The zero subspace is already
excluded by nonvanishing.

\begin{prop}[An exact rank criterion]\label{prop:criterion}
Assume $\rho>0$. If the common vanishing locus in $\Lie J$ of
the $\rho$-minors is contained in a finite union of proper linear
subspaces over $\Qb$, the logarithm matrix has rank $\rho$.
The criterion is effective given $\Lie J$. It holds when
$\dim J\le2$.
\end{prop}
\begin{proof}
The assertion follows from the independence just proved. The
geometric containment remains valid over $\Cp$ by the
Nullstellensatz. To test it, decompose the locus over $\Qb$ into
irreducible components and test whether each component has a
nonzero vanishing linear form. An irreducible set contained in a
finite union of closed sets is contained in one of them.
In at most two variables every nonzero homogeneous minor of
positive degree factors over $\Qb$ into linear forms.
\end{proof}

The case $\rho=0$ is automatic. In particular equality with
$\rho$ can sometimes be established without computing even one
digit of a logarithm.

\chapter{An algorithm for the Lie algebra}
\label{sec:effective}

We give the effective part of the argument in detail. All input
varieties and maps are given by equations on finite charts over
a number field. We assume valid presentations of the objects in
question. Maps can equivalently be given by regular formulas on
a finite refinement. The algorithms here concern termination,
without complexity bounds. They neither enumerate a Mordell--Weil
basis nor start with a list of all subgroups of $G$.

\begin{thm}\label{th:Lie}
Given a commutative group scheme $F$ of finite type over a
number field $K$ and $x\in F(K)$, the Lie algebra of
$(\overline{\Z x}^{\,\mathrm{Zar}})^0$ is computable as a
$K$-subspace of $\Lie F$.
\end{thm}

We will use searches through finite algebraic certificates.
One can enumerate number fields in $\Qb$ containing $K$,
equations, finite refinements of covers, and proposed regular
maps together with their denominators on the charts.
Identities, covering assertions, inclusions and surjectivity
on geometric points can be checked by elimination. The varieties
used in these checks are reduced. Smoothness can be checked by
the Jacobian criterion. Geometric irreducible components can be
computed by polynomial factorization and primary decomposition,
including on overlaps. In characteristic zero the connected
component of a group containing the identity is its geometric
irreducible component containing that point. Vector spaces computed
over finite extensions can be descended, when invariant, by
reduced echelon form. In searches with several unknowns we
enumerate the finite data together.

\section{The abelian variety part}

We need two termination arguments. The first uses Faltings'
isogeny theorem \cite{falt}, the second the quadraticity of
the canonical height. We use the theory of line bundles and
isogenies in \cite{av}. Let $A/K$ be an abelian variety
of dimension $h>0$.

\begin{lem}\label{lem:end}
One can compute a basis of $\End_K(A)\otimes\Q$ represented
by actual endomorphisms.
\end{lem}
\begin{proof}
Enumerate homomorphisms defined over $K$ and retain independent
ones. The differential representation is faithful because a
homomorphism with zero differential has zero-dimensional
connected image. Linear independence here is over $\Q$, tested
in the space of $h$ by $h$ matrices over $K$ by expanding
coefficients in a rational basis of $K$.

For an upper bound fix a prime $\ell$. At level $j$, solve
$[\ell^j]P=0$ over $\Qb$, compute the splitting field, and
enumerate the finite Galois action in a module basis of
$A[\ell^j]$. Form the linear system in $(2h)^2$ unknowns
expressing commutation with all matrices of this action. A minor
of order $s$ nonzero modulo $\ell^j$ certifies that the dimension
of the commutant on the rational Tate module is at most
$(2h)^2-s$. Indeed, lift the chosen basis to a Tate basis and
the group elements to absolute Galois elements. The lifted minor
is nonzero over $\Q_\ell$.

For the reverse approximation, fix a Tate basis. The row span of
all commutation equations is generated by finitely many rows.
Some maximal minor on this finite system is nonzero and remains
nonzero modulo a sufficiently high power. At that level the rows
occur among the finite equations. The ideal of minors of a given
order is unchanged by invertible base changes in the unknowns
and equations, so the finite computation detects the order
regardless of its chosen basis. Faltings identifies the rational
Tate commutant with $\End_K(A)\otimes\Q_\ell$. Thus the best upper
bound eventually meets the size of the independent list. Run the
two searches concurrently and stop when they agree.
\end{proof}

\begin{lem}\label{lem:rel}
For $P_1,\ldots,P_u\in A(K)$ one can compute a rational basis
of the relations modulo torsion.
\end{lem}
\begin{proof}
Enumerate integral combinations and witnesses that a positive
multiple is zero. In parallel, certify independent sublists by
strictly positive determinants of their N\'eron--Tate Gram
matrices. We detail the accuracy available in this step.

Choose a symmetric ample line bundle, for instance the product
of a very ample bundle with its pullback under inversion. A high
power is very ample and normally generated. In the resulting
embedding, duplication is represented by quartics $D_i$ without a
common zero on $A$, by the duplication identity
$[2]^*\mathcal L\simeq\mathcal L^{\otimes4}$ for symmetric
$\mathcal L$. One can equivalently search for such an embedding
and quartics, checking symmetry of the hyperplane bundle by
exhibiting an isomorphism. A closed embedding can be certified by
providing equations for the image and inverse maps. Normal
generation is used only for existence of the required formulas.

For the logarithmic projective height of this embedding compute
a constant $C$ with
\[
           |h(2P)-4h(P)|\le C .
\]
Here and below $h(P)$ denotes height, independently of the
notation for dimension. For the upper bound evaluate the
quartics using the coordinate maximum at each place. For the
lower bound find identities
$X_j^N=\sum_i R_{ji}D_i$ modulo the homogeneous ideal of $A$,
where the $R_{ji}$ are homogeneous of degree $N-4$. Such
identities exist for large $N$ by the projective
Nullstellensatz. They give the reverse bound by cancelling
the $(N-4)$th power of the coordinate maximum. Coefficient
bounds and the number of terms at the infinite places supply
computable local constants. Only finitely many finite places
need constants above one, detected from denominators.
Consequently $4^{-n}h(2^nP)$ has error at most
$C/(3\cdot4^n)$ as an approximation to the canonical height.
Polarization gives certified approximations for every Gram
entry.

For completeness the canonical height is quadratic by the
parallelogram identity. The theorem of the cube for the
symmetric bundle gives this identity for heights up to a
bounded error by functoriality and additivity of Weil heights.
Applying it to $2^nP,2^nQ$ and dividing by $4^n$ removes that
error. On an independent sublist modulo torsion the resulting
real Gram matrix is positive semidefinite by nonnegativity
on integral vectors and homogeneity. A nonzero real kernel
vector would, by rounding its integer multiples componentwise,
give infinitely many distinct integer vectors with bounded
quadratic value. Their point combinations are distinct and
have bounded projective height over $K$, contradicting
Northcott finiteness. This proves strict positivity.
Stop when the two dimensions found sum to $u$.
\end{proof}

For $a\in A(K)$ compute the subspace of rational endomorphisms
sending $a$ to zero in $A(K)\otimes\Q$ by applying
Lemma~\ref{lem:rel} to the images of $a$ under the maps from
Lemma~\ref{lem:end}. Clear denominators in a basis and take the
identity component of the intersection of their kernels. This is
precisely the connected cyclic closure $B$ of $a$. In one direction
all the maps kill $B$. In the other direction Poincar\'e
reducibility over $K$ provides a rational projection onto a
complement with connected kernel $B$, in the sense of the
identity component after clearing denominators. Indeed use a
$K$-polarization and the connected kernel of its composition
with restriction to the dual of $B$ as a complement. A positive
multiple of $a$ lies in $B$, so this projection belongs to the
space just computed. One can also see the equality at the level
of Lie algebras by intersecting the differential kernels.
A zero-dimensional abelian variety requires none of the searches.

\section{Reduction to characters of an extension}

Write $J_x$ for the connected cyclic closure sought in
Theorem~\ref{th:Lie}. A positive multiple of $x$ gives the same
$J_x$, since the original cyclic group is a finite union of
cosets of the new one. Take such a multiple in $F^0$ and replace
$F$ by $F^0$. Chevalley's structure theorem \cite{brion}
gives
\[
        0\longrightarrow L\longrightarrow F
          \xrightarrow{\pi} A\longrightarrow 0
\]
with $A$ abelian and $L$ connected affine. Search for a smooth
geometrically connected projective group over $K$, a surjection
onto it over $K$, and over some finite extension an isomorphism
of the kernel with $\Gm^t\times\Ga^v$. This terminates by the
structure of commutative affine groups in characteristic zero.
Compute $B$ as above for $\pi(x)$ and replace $F$ by
$\pi^{-1}(B)$ and $x$ by a positive multiple belonging to it.
This inverse image is connected since its kernel and target are
connected and the map is smooth and surjective. These
replacements preserve $J_x$ as an embedded subgroup of the
original ambient group.

Now $J_x$ maps onto $B$. The quotient $F/J_x$ is a quotient
of $L$ since $F=L+J_x$, and hence is affine. Over $\Qb$ its
multiplicative and additive characters separate tangent vectors.
It follows that
\begin{equation}\label{eq:characters}
       \Lie J_x=\bigcap_\chi\ker(d\chi)
\end{equation}
after scalar extension, where $\chi$ ranges over multiplicative
characters with $\chi(x)$ torsion and additive characters with
$\chi(x)=0$. These characters kill $J_x$ by density, and all
characters of the quotient pull back to such characters. We give
finite procedures for the intersection.

\section{The multiplicative characters}

After splitting $L$, restriction injects the character lattice
of $F$ into $\Z^t$. Indeed a map to $\Gm$ factoring through
$B$ is constant by properness. Form the line bundles $M_i$ on
$B$ associated to the standard basis characters of the
$L$-torsor $F\to B$. The torsor is Zariski locally trivial since
split torus torsors are tuples of invertible sheaves and vector
group torsors are trivial over affines. Trivializations may
therefore be found by search. Translation on $B$ lifts to
translation on $F$ over $\Qb$, hence each $M_i$ is translation
invariant and belongs to $\Pic^0(B)$ \cite{av}.

A combination $e\in\Z^t$ extends precisely when the associated
line bundle $\bigotimes_i M_i^{e_i}$ is geometrically trivial.
An extending character gives a nowhere zero equivariant function
on the torsor. Conversely choose such a function $f$ from a
trivialization, with the convention for the associated bundle
that $f(y+l)=f(y)e(l)$, and normalize $f(0)=1$. Then
\[
               \frac{f(y+z)}{f(y)f(z)}
\]
descends by local trivializations to a regular function on
$B\times B$. It is constant and equals one, proving the assertion.

To obtain the rational span of the extendible lattice, fix an
ample bundle $H$ on $B$. The homomorphism
$b\mapsto t_b^*H\otimes H^{-1}$ onto $\Pic^0(B)$ is an isogeny.
Search for preimages of each $M_i$ over finite extensions,
together with bundle isomorphisms, checked using transition
functions. Compute their relations modulo torsion over a common
number field by Lemma~\ref{lem:rel}. The isogeny has finite
kernel, so these relations give exactly the desired rational
span. For integral representatives of a basis, search for
extensions to $F$ of positive multiples, which exist since the
obstruction bundles are torsion.

It remains to take relations modulo torsion among the values of
these extending characters at $x$. For algebraic numbers in a
common field, record valuations at the finitely many supporting
prime ideals and logarithms of the archimedean absolute values.
The image of the group of such units is discrete with kernel
the roots of unity. Indeed bounded valuations and bounded
archimedean coordinates give bounded denominators and bounded
conjugates, hence finitely many elements. The kernel is a finite
group by the same argument. Real rank of a finite list of
these vectors therefore equals its rational rank. Enumerate
torsion witnesses and certify nonzero real minors by approximation
until their ranks account for the whole list. Applying the
resulting rational combinations to the differentials computes
the multiplicative part of \eqref{eq:characters}.

\section{The additive characters}

Take a smooth projective compactification $Y$ of $F$ over a
finite extension. Existence follows by quasi-projectivity of
algebraic groups and resolution of singularities in characteristic
zero \cite{res}. Search for equations, a smooth projective variety, and an
isomorphism of $F$ with a dense open subset. Translate a basis
of cotangent vectors at zero to compute all invariant
differentials. Choose an effective hypersurface section $D$ on
$Y$ bounding their poles, by searching for a homogeneous
polynomial $P$ nonzero on the generic point of $Y$ such that
multiplication by $P$ makes each differential a regular twisted
form. Regularity may be certified by giving regular formulas
on a cover. One can take a power of a hypersurface containing
the pole loci.

If $f:F\to\Ga$ is an additive character then $df$ is invariant.
At a prime divisor of $Y$ where $f$ has pole order $k>0$,
$df$ has pole order $k+1$. Indeed for a uniformizer $u$ the
leading term in $d(u^{-k}v)$, with $v$ a unit, is
$-kvu^{-k-1}du$, and $du$ is nonzero modulo the divisor at its
generic point by smoothness and characteristic zero. Thus
$f\in H^0(Y,\mathcal O_Y(D))$.

This space can be computed after increasing $D$ by a multiple
if needed. Take a finite graded free resolution of the
homogeneous ideal of $Y$ in the ambient polynomial ring, computed
by syzygies. Raise $P$ to a power so its degree $N$ is at least
all shifts in that resolution. After sheafification and twisting
by $N$, every free term is acyclic in positive degree by
projective space cohomology. The exact sequences of successive
kernels give $H^1(\mathcal I_Y(N))=0$. Thus the needed rational
functions are represented by degree-$N$ forms divided by this
new $P$, with linear relations given by the ideal.

Impose $f(y+z)=f(y)+f(z)$ as a rational identity by clearing
denominators. This is a linear condition. Every solution is
regular on $F$. For a point $y_0$ choose $a$ such that $a$ and
$y_0+a$ are in the regular locus of the given formula.
The rational identity holds everywhere on the open domain
where all three terms are regular by density. Hence near $y_0$
the expression $f(y+a)-f(a)$ gives a regular representative.
This also computes the evaluation at $x$ by search over finite
extensions. Finally impose $f(x)=0$ and take the differentials
of a basis. This completes \eqref{eq:characters}. The space
descends to $K$ since the original cyclic closure is defined
over $K$, proving Theorem~\ref{th:Lie}.

\section{Certifying a nonzero logarithm minor}

With $K=\Q$ apply the theorem to $F=G^m$. Formula~\eqref{eq:min}
and polynomial calculations on minors now compute both bounds.
To verify equality with a given bound $d$ there is nothing to
check for $d=0$. Otherwise compute the logarithms to increasing
absolute precision until some $d$-minor is certified nonzero.
Here are details to justify this procedure for arbitrary input
charts, including at $2$.

Choose smooth local coordinates at the identity by the
Jacobian criterion. Use an invertible minor to write the
dependent variables by implicit equations with identity
Jacobian in them. Make the linear change subtracting their
linear dependence on the free variables. Scale both sets by
a common sufficiently high power of $p$ and divide each
normalized equation by that power. Every term of degree at
least two can thus be made integral. Regular formulas for the
group law and inverse on this chart can be treated at the same
time by normalizing unit denominators at the origin and
shrinking further. Their linear terms in free coordinates are
addition and negation. This gives an integral formal implicit
recursion and an integral formal group law in scaled coordinates.
The series converge on $p^2\Z_p^{\dim G}$. The implicit solution
is unique there by the contraction estimate for terms of degree
at least two. The ball defines an open subgroup, and membership
on the original chart can be tested using the scaled coordinates,
including the dependent variables. Search for a common positive
multiple of the generators in this subgroup.

For a point with free coordinate vector $T_0$ in the ball put
$T_{j+1}=[p]T_j$. Writing $v$ for minimum valuation, we have
\[
 v(T_j)\ge j+2,\qquad
 v\big(p^{-j-1}T_{j+1}-p^{-j}T_j\big)\ge j+3 .
\]
These follow by bounding the remainder after $pT_j$ by
valuation $2v(T_j)$. The limit of $p^{-j}T_j$ is the local
logarithm. Indeed applying the analytic logarithm with
differential the identity to $T_j$ gives $p^j$ times the
logarithm of $T_0$, and the nonlinear terms disappear after
division in the limit. Equivalently the estimates construct that
logarithm directly. Divide by the common multiple and convert
tangent bases. Certified error bounds now suffice to recognize
any nonzero minor eventually. This proves parts 1 and 2 of
Theorem~\ref{th:main}.

\chapter{Split tori and the sharp factor two}
\label{sec:split}

Let $G=\Gm^d$ and let the generators have rational coordinates
which are $p$-units. Passing to squares makes them positive and
preserves the three ranks by finite index and invariance of the
connected cyclic closure. For the distinct primes $q_i$ occurring
in the coordinates, put
\[
   (A_i)_{hj}=\operatorname{ord}_{q_i}(g_j)_h,\qquad
   M(X)=\sum_{i=1}^{s} X_i A_i,\qquad
   \ell_q=\log_p q.
\]
We use the identification of the Lie algebra of the torus with
the coordinate space by logarithmic differentiation.

\begin{prop}\label{prop:tor}
In these coordinates $\A=\operatorname{span}_\Q\{A_i\}$.
In particular
\[
  a_p=\rank M((\ell_{q_i})_i),\qquad
  \rho=\rank_{\Q(X)}M(X),\qquad b=\nr\A .
\]
Under $(\nH_p)$, $a_p=\rho$.
\end{prop}
\begin{proof}
A character on the tuple torus kills $J$ precisely when its
value at the tuple is torsion. By prime factorization this says
its exponent vector annihilates the entries of each $A_i$ read
as a single vector. Characters cutting out a subtorus span its
tangent annihilator, giving the matrix space assertion. The
rank formulas follow. Every minor of $M$ is homogeneous, so
$(\nH_p)$ suffices for the last equality.
\end{proof}

The following comparison takes place before imposing any
hypothesis on polynomial relations. It applies as well to
matrices made from algebraic units at a chosen embedding.

\begin{lem}\label{lem:wm}
Suppose $\lambda_i$ are $\Q$-linearly independent $p$-adic
logarithms of algebraic numbers that are units at the chosen
place. Let $B_i$ be rational matrices of a common size and put
$\mathcal B=\operatorname{span}_\Q\{B_i\}$. Then
\[
          \nr\mathcal B\ \le\
          2\rank_{\Cp}\Big(\sum_i\lambda_i B_i\Big).
\]
\end{lem}
\begin{proof}
Let $c=\nr\mathcal B>0$. By Lemma~\ref{lem:square} restrict to
$c$ rows and $c$ columns where the resulting space has no
shrunk subspace, that is, no $U$ with $\dim\mathcal B U<\dim U$
for the restricted matrices. The restricted specialization is
a matrix of logarithms of algebraic numbers, since denominators
can be cleared by multiplying the whole matrix by a common
integer. A further common multiple puts the numbers inside a
small principal-unit group if needed.

If the specialized rank were less than $c/2$, the $p$-adic
Waldschmidt--Masser theorem \cite[Theorem~5.1]{das} would give
invertible rational row and column transformations producing
a zero block of size $u$ by $v$ with $u+v>c$. Each zero is a
rational combination of the $\lambda_i$, so the same block
vanishes in every transformed coefficient matrix. The $v$
corresponding domain vectors then span a space whose image
span has dimension at most $c-u<v$. This is impossible. The
unrestricted specialization has at least the restricted rank.
\end{proof}

Since a unit in a finite extension of $\Q_p$ with zero
logarithm is a root of unity, prime factorization gives the
required linear independence of the $\ell_{q_i}$. This proves
$b\le2a_p$. In contrast the purely symbolic inequality
$b<2\rho$ for $\rho>0$ follows from
\cite[Proposition~1.11]{dm}. The latter strictness alone
would give no strict inequality with $a_p$ on the right.

\section{An additive block}

For $G=\Ga^e\times\Gm^d$ over $\Q$, denote the additive generator
matrix by $C$ and let $D$ have columns a rational basis of
$\ker C$. Put $c=\rank C$ and
$\mathcal D=\operatorname{span}_\Q\{A_iD\}$.
\begin{cor}\label{cor:mixed}
For this product,
\[
 \begin{aligned}
 b&=c+\nr\mathcal D,&\quad \rho&=c+\sr\mathcal D,\\
 a_p&=c+\rank\big(M((\ell_{q_i})_i)D\big),& b&\le 2a_p-c .
 \end{aligned}
\]
In particular the sharp factor two also holds
for split connected commutative affine groups.
\end{cor}
\begin{proof}
The connected cyclic closure is the product of its additive
line (possibly zero) with its torus projection, since connected
subgroups of a vector group times a torus split into their
two parts in characteristic zero. Thus the generic matrix has
blocks $ZC$ and $M(X)$ with independent variables. For either
kind of ordinary rank use projection onto the additive block
and then restriction to its kernel. For $b$, the expression
minimized is
\[
 m-\dim(U\cap\ker C)+\dim\sum_i A_i U .
\]
Replacing $U$ by $U\cap\ker C$ cannot increase it. This proves
the formula for $b$, and Lemma~\ref{lem:wm} applies to the
restricted matrices.
\end{proof}

\section{Examples with optimal ratio}

For three distinct primes $q_1,q_2,q_3$ outside $p$ take
\[
 (1,q_3,q_2^{-1}),\qquad(q_3^{-1},1,q_1),\qquad
 (q_2,q_1^{-1},1).
\]
The logarithm matrix is the cross product with the vector of
the three logarithms. Its rank is two. The matrix space is
the full space of skew-symmetric matrices of size three. The
image span of a line generated by $u\ne0$ is $u^\perp$ and
the image span of a plane is the entire target, so $b=3$.

More generally fix $k\ge1$ and take $V=\Q^{2k+1}$. In the
standard exterior bases put
\[
     A_i:\bigwedge^k V\longrightarrow\bigwedge^{k+1} V,
          \qquad y\longmapsto e_i\wedge y .
\]
These are square matrices of size $m=\binom{2k+1}{k}$.
Choose $2k+1$ distinct rational primes $q_i$ and use the columns
of $(\prod_i q_i^{(A_i)_{hj}})_{hj}$ as generators in $\Gm^m$.
This is the exterior multiplication family of \cite{dm} read
as prime exponents.

\begin{thm}\label{th:wedge}
For every $p$ outside the chosen primes the following hold.
\[
   b=\rank_\Z\Gamma=m,\qquad
   a_p=\rho=\binom{2k}{k},\qquad
   \frac b{a_p}=\frac{2k+1}{k+1}.
\]
\end{thm}
\begin{proof}
Exterior multiplication by any nonzero vector has rank
$\binom{2k}{k}$ by putting the vector first in a basis and
counting wedges omitting it. This applies to the logarithm
vector and to the generic one.

Use the real inner products making the exterior bases
orthonormal. Counting absent and present indices gives
\[
    \sum_i A_i^*A_i=(k+1)I,\qquad
    \sum_i A_i A_i^*=(k+1)I .
\]
In particular the common kernel is zero and the generators
are independent by prime factorization. For $U$ a subspace of
the domain, set $W=\sum_i A_i U$. With orthogonal projections
onto their real spans and the Frobenius norm, we have
\[
 \begin{aligned}
 (k+1)\dim U
 &=\sum_i\|A_i P_U\|_F^2=\sum_i\|P_W A_i P_U\|_F^2\\
 &\le\sum_i\|P_W A_i\|_F^2=(k+1)\dim W .
 \end{aligned}
\]
Hence no subspace shrinks. Formula~\eqref{eq:min} gives $b=m$.
\end{proof}
The ratios tend to two and the gaps tend to infinity. This
completes the proof of Theorem~\ref{th:main}.

\section{An abelian variant}

Here is a variant linking the exterior calculation to the
abelian component of the algorithm. Let $A/\Q$ be simple over
$\Q$ of dimension $h>0$ with $\End_\Q(A)\otimes\Q=\Q$.
Suppose $P_1,\ldots,P_{2k+1}$ are independent in $A(\Q)$.
Use the same matrices as in Theorem~\ref{th:wedge}, taking
\[
           (g_j)_a=\sum_i (A_i)_{aj}P_i\quad\text{in }A,
                  \qquad G=A^m.
\]
Set $n=2k+1$ and let $l$ be the rank over $\Q_p$ of the
$h$ by $n$ matrix of logarithms of the $P_i$. Then
\[
 \begin{aligned}
    b&=m,\\
    a_p&=m-\binom{n-l}{k-l},\qquad
    \rho=m-\binom{n-l_0}{k-l_0},\qquad l_0=\min(n,h),
 \end{aligned}
\]
with binomial coefficients having negative lower index read
as zero.

Indeed the point $(P_i)_i$ generates a Zariski-dense cyclic
subgroup of $A^n$. A proper connected closure would give a
nonzero rational endomorphism killing it by reducibility.
Taking a nonzero row and clearing denominators gives an
integral combination of the $P_i$ that is torsion, impossible.
The homomorphism $A^n\to G^m$ defined by the displayed formulas
thus has image $J$. Its differential gives, in a tangent basis
of $A$, $h$ independent blocks of exterior multiplication with
generic vectors. For a rational exponent subspace $U$ the
image span is the direct sum of $h$ copies of $\sum A_i U$.
The projection calculation in Theorem~\ref{th:wedge} gives
$b=m$. For actual logarithms each block uses the corresponding
row of the logarithm matrix. For $l$ independent rows extend
them to a basis of the $n$-space. The common kernel on
$\bigwedge^k$ is spanned by the basis wedges containing the
first $l$ indices. Its dimension is $\binom{n-l}{k-l}$, and
the generic calculation uses $l_0$ in the same way.

For an elliptic curve the endomorphism hypothesis over $\Q$
follows by the faithful differential on a rational line, and
$l=1$ since a nontorsion point has nonzero logarithm. This
recovers the elliptic example of \cite[\S7.3]{wald} at $k=1$
and gives the same ratios as Theorem~\ref{th:wedge} whenever
the required independent rational points exist. No
unboundedness of rational elliptic ranks is assumed.

\chapter{Two coordinates per generator}
\label{ch:graph}

The examples from exterior multiplication can have many
nonidentity coordinates per generator. There is a precise
change in the answer when each generator has only two. In this
chapter we analyze the graph construction of \cite{graphs}
and include signed prime powers. This allows positive rational
coordinates with denominators. A proof for this class needs
both ordinary commutative multiplication and the order of
letters in a free group.

\section{The two tests}

Let $g_1,\ldots,g_m$ generate a subgroup of $(\Q_{>0}^\times)^d$.
Assume that each nonidentity coordinate is $q^n$ for a prime
$q\ne p$ and an integer $n\ne0$. Each generator has at most two
nonidentity coordinates. The input can give the primes and
signed exponents separately. Discard the identity generators.
Form a graph with one vertex per coordinate. A column with
entries $q^n,r^k$ in distinct coordinates $i,j$ is an edge between
those vertices with end labels $(q,n),(r,k)$. A column supported
at a single vertex marks that vertex. There may be parallel
edges and isolated vertices.

Let $F$ denote the free group on the letters $X_q$ attached
to the distinct primes. Assign to a step from $i$ to $j$ over
the displayed edge the pair in $\Q^\times\times F$
\[
               \left(-\frac{n}{k},\,X_q X_r^{-1}\right).
\]
Reversal takes the inverse. Multiply these pairs along an
oriented walk in its given order. The commutative version of
the pair keeps the first entry and replaces the second by
the vector of total exponents, its image in the abelianization
of $F$. Call a walk freely balanced if its pair is the
identity and commutatively balanced if its commutative pair
is the identity.

\begin{thm}\label{th:graph}
For a connected component on $v$ vertices the contributions
to $b$ and $\rho$ are as follows.
\begin{enumerate}
\item A mark gives contribution $v$ to both.
\item In the absence of a mark, $\rho=v-1$ exactly when
all closed walks are commutatively balanced. Otherwise
$\rho=v$.
\item In the absence of a mark, $b=v-1$ exactly when all
closed walks are freely balanced. Otherwise $b=v$.
\end{enumerate}
The contributions add across components. Both tests take
deterministic polynomial time in the labelled graph input.
One has $b\le4\rho/3$ for positive exponents and
$b\le3\rho/2$ for signed exponents. Both constants are sharp
in examples having $a_p=\rho$ at every admissible prime.
\end{thm}

The statement assumes no polynomial independence of
logarithms. For $a_p$, use instead the scalar
$-n\ell_q/(k\ell_r)$ on each step. The same rule with every
closed walk of product one gives the actual rank. We address
when that scalar test agrees with the commutative rule below.

\begin{proof}[Components and commutative rank]
The matrix $M(X)$ from Proposition~\ref{prop:tor} has two
entries $nX_q,kX_r$ on the indicated column. The coordinates
of a left null vector obey
\[
                   z_j=-\frac{nX_q}{kX_r} z_i .
\]
All these multipliers are nonzero, so a spanning tree determines
the vector from its value at the root. A mark forces that
value to be zero. Otherwise a nonzero value is possible if
and only if the propagation agrees along every closed walk.
Independence of the indeterminates gives exactly the commutative
test. Substitution of the nonzero prime logarithms gives the
assertion about actual rank.

Ordinary ranks add across components since the matrix is block
diagonal up to permutations. For $b$, a direct sum of minimizing
domain subspaces gives an upper bound by the sum of the minima,
even when the same prime occurs in both blocks. To prove the
reverse inequality take two blocks with domains $V_1,V_2$
and targets $W_1,W_2$. For $U\subseteq V_1\oplus V_2$ put
$U_1=U\cap V_1$ and $U_2=\operatorname{pr}_2 U$. The
intersection of $\A U$ with $W_1$ contains the first block's
image span on $U_1$, and the projection onto $W_2$ is the
second block's image span on $U_2$. Thus the image dimension
is at least the sum of these two dimensions, while
$\dim U=\dim U_1+\dim U_2$. Apply \eqref{eq:min} and induct.
\end{proof}

\section{A witness for full noncommutative rank}

We give both directions of the free group test. For the
direction requiring a matrix substitution, the following
elementary real representation suffices.

\begin{lem}
For any finite alphabet one can assign matrices of determinant
one in $\Mat_{2,2}(\R)$ to the letters so that every nonidentity
free word evaluates to a matrix without eigenvalue one.
\end{lem}
\begin{proof}
On the real projective line choose two distinct points for
each letter, with all points distinct. Choose pairwise disjoint
closed intervals with these points in their interiors, one
attracting and one repelling for each letter. A conjugate of
$\operatorname{diag}(t,t^{-1})$, $t>1$, has its attracting
and repelling lines at the chosen points. For large $t$ it takes
the complement of the repelling interval strictly into the
attracting interval. The inverse does the same with the roles
reversed. These assertions follow in the diagonal coordinates
from uniform convergence on compact sets away from the
repelling line.

Assign to an inverse letter the inverse matrix and interchange
its intervals. For a nonempty cyclically reduced word, acting
on column lines from right to left, the attracting interval
of the first letter maps strictly into itself. At each step
the preceding interval avoids the repelling interval of the
next map because inverse letters are not adjacent, including
at the cyclic join. The inverse word similarly maps the
repelling interval of the last letter strictly into itself.
These intervals are disjoint. Each self-map has a fixed
point by the interval fixed-point theorem. Hence the word
has two distinct real eigenlines and is not a scalar, since
it contracts an interval strictly into itself. With determinant
one it cannot have eigenvalue one. Every nontrivial word is
conjugate to a cyclically reduced nonempty word.
\end{proof}

In a component of full commutative row rank the assertion
$b=v$ follows at once. In the remaining case, with no marks,
every closed walk has first entry one. Suppose one such walk
has nonempty reduced word. Substitute the matrices of the
lemma to obtain
\[
                        \sum_q A_q\otimes X_q
\]
where $A_q$ now denotes the coefficient matrix for this
component. A left null vector has one row pair $z_i$ per
vertex. The row pairs propagate by
\[
                 z_j=-\frac nk z_i X_q X_r^{-1}.
\]
The selected walk forces its initial pair to be zero. By
connectedness the substituted matrix has full row rank $2v$.
For any rational subspace $U$ of the component domain, the
realification tensored with $\R^2$ maps into the corresponding
extension of $\A U$ tensored with $\R^2$. Thus its total
rank cannot exceed twice the expression minimized in
\eqref{eq:min}. It follows that $b=v$.

\section{A witness for the deficient case}

Assume instead that the component has no marks and every
closed walk is freely balanced. Fix a root. Write $(c_i,P_i)$
for the pair of a path from that root to $i$. Any two paths
give the same pair by following one with the reverse of the
other. In particular, across an oriented edge as above,
\[
             c_j=-\frac nk c_i,\qquad
             P_i X_q=P_j X_r .
\]
The distinct words $P_i$ form a set of size $h$. On the target
space define a surjection
\[
                \pi:\Q^v\to\Q^h,\qquad
                e_i\longmapsto c_i e_{P_i}.
\]
An edge column of $\pi M(X)$ is
\[
                n c_i (X_q e_{P_i}-X_r e_{P_j}).
\]
The symbols in this polynomial expression are commuting
indeterminates. We use their corresponding free letters to
organize the columns.

Make a bipartite graph whose left vertices are the distinct
$P_i$ and whose right vertices are the distinct words
$R=P_i X_q=P_j X_r$ arising from edges. Join a left vertex
$P$ to a right vertex $R$ once if a letter satisfying
$P X_q=R$ occurs there. It is unique for fixed $P,R$.
This simple bipartite graph is a forest. Indeed a simple
cycle would read
\[
            X_{q_1}X_{r_1}^{-1}\cdots
            X_{q_a}X_{r_a}^{-1}=1
\]
in the free group, with consecutive letters distinct at every
turn, since equality of two consecutive letters would repeat a
vertex. Such a nonempty reduced word is impossible.

For each right vertex of degree $j$, the projected columns
assigned to it are scalar multiples of differences of $j$
fixed vectors in the rational space of polynomial columns.
Their rational span therefore has dimension at most $j-1$.
Summing gives at most $h-1$, since the forest has at most
its number of vertices minus one edges. This includes the
case with a single isolated vertex. Let $U$ be the rational
kernel of the map sending a vector of constant column
coefficients to its projected polynomial column. Then
\[
           \operatorname{codim} U\le h-1,\qquad
           \A U\subseteq\ker\pi,\qquad
           \dim\ker\pi=v-h.
\]
Formula~\eqref{eq:min} gives $b\le v-1$. Since the ordinary
rank is $v-1$, equality follows. The construction is an
explicit minimizing subspace certificate.

\section{The sharp constant and its limitations}

For the stated bound $4/3$ we must examine short cycles
carefully. A two-edge closed walk has word of the form
$X_a X_b^{-1}X_c X_d^{-1}$. Commutative balance forces a
matching of the two positive letters with the two negative
ones, and either matching allows free cancellation. A
three-edge cycle has word of length six. For positive
exponents it has a negative first entry, so it cannot be
commutatively balanced. With signed exponents, however, it
may have first entry one. A balanced nontrivial free word
of length six is then possible.

The ratio contributed by a component with a gap is
$v/(v-1)$. A component with at most two vertices has no
gap, by the two-edge calculation applied to a spanning tree
and each extra edge. Thus $v\ge3$ in the signed case. For
positive exponents there are no odd cycles in a gap component.
On three vertices all fundamental cycles of a bipartite
multigraph are two-edge cycles, so $v\ge4$ in that case.
Summation proves both bounds, since an isolated unmarked
vertex contributes zero to both ranks.

For sharpness with positive exponents take a four-cycle with
departure primes $a,b,c,d$ in cyclic order and arrival primes
$c,d,a,b$, all distinct among the four named primes. Use
exponent one everywhere. Its cycle word is
\[
             X_a X_c^{-1} X_b X_d^{-1}
                    X_c X_a^{-1} X_d X_b^{-1}.
\]
It is commutatively balanced, but already reduced and nonempty.
The scalar gain is one at every admissible prime, giving
$a_p=\rho=3$ and $b=4$. For signed exponents use a triangle
with departures $a,b,c$, arrivals $c,a,b$, and exponent $-1$
at every departure and $1$ at every arrival. Now the gain is
again one while the word
$X_a X_c^{-1}X_b X_a^{-1}X_c X_b^{-1}$ is reduced. This gives
$a_p=\rho=2$, $b=3$, the skew-symmetric example in another
ordering. Disjoint unions give arbitrarily large gaps in
both classes.

To implement the tests, propagate a pair along the spanning
tree and compare across every other edge. This suffices
because a potential on vertices certifies every closed walk
simultaneously. Each pair uses a path of length at most $v-1$,
so its scalar has bit length bounded by the sum of the bit
lengths of the tree labels up to a constant factor, and its
word has length at most $2(v-1)$. A stack with inverse
cancellation implements reduction, and integer counters
implement abelianization. This proves Theorem~\ref{th:graph}.

\begin{cor}
If each connected component involves at most two distinct
prime letters, then $a_p=\rho=b$ unconditionally.
\end{cor}
\begin{proof}
In a two-letter alphabet every step word is a power of
$X_q X_r^{-1}$. Its cyclic subgroup maps injectively to the
abelianization. Also $\ell_q/\ell_r$ is transcendental, for
otherwise the logarithm vector of $(q,r)$ would lie on an
algebraic line, contradicting the analytic subgroup argument
in Chapter~\ref{sec:tangent} since $q,r$ are multiplicatively
independent. A product of step scalars can therefore be one
only when the exponent of the ratio is zero and the rational
factor equals one. The one-letter case is immediate.
\end{proof}

\begin{prop}
For prime labels with exponent one, the test $a_p=\rho$ on
all unmarked cycles at a fixed $p$ is equivalent to the
following assertion. Distinct monomials of equal total degree
in the $\ell_q$ for $q\ne p$ never have equal or opposite values.
For arbitrary signed exponents the analogous assertion about
monomials is that their quotient cannot be rational.
\end{prop}
\begin{proof}
Each sufficiency follows from the gain test. Conversely, given
a forbidden relation write the two monomials as products of
the same number of factors, repeating a label as often as its
exponent. Make one list the departure labels of a cycle and
the other the arrival labels. Append common factors to ensure
length at least three and, for exponents one, choose parity so
that the sign in the relation agrees with the sign of the
cycle. With signed powers choose a single pair of end exponents
whose negative ratio absorbs the required rational factor
and the other signs. The gain on the resulting cycle is
one at the logarithms and is not identically one on the
indeterminates, a contradiction.
\end{proof}

Thus for two-coordinate columns the relevant identities are
binomial. The next chapter shows that one more coordinate
per column already allows the full range of homogeneous
polynomial relations.

\chapter{Equality and symbolic determinant testing}
\label{sec:pit}

Fix $p$. The input now consists of the positive rational
coordinates of $m$ generators in $\Gm^d$, all $p$-units,
in explicit binary encoding. Let $\mathrm{SD}_{\ne0}$ be the
decision problem of whether a square matrix of rational affine
linear forms has nonzero determinant in the commutative
polynomial ring. Coefficients are in binary and the matrix
is given explicitly.

\begin{thm}\label{th:pit}
Assuming $(\nH_p)$, deciding $a_p=b$ is polynomial-time many-one
equivalent to $\mathrm{SD}_{\ne0}$. The reduction from
$\mathrm{SD}_{\ne0}$ lands in instances satisfying all of
the following promises unconditionally.
\begin{enumerate}
\item $d=m$, $b=m$, $a_p\in\{m-1,m\}$.
\item Each coordinate is either $1$ or a prime different from $p$.
\item Each generator has at most three nonidentity coordinates,
and each coordinate is nonidentity for at most three generators.
\end{enumerate}
On this promised family the universal assertion that $a_p=\rho$
for every prime assignment is itself equivalent to $(\nH_p)$.
\end{thm}

\section{From coordinates to one determinant}

To avoid a factorization oracle, first express all coordinates
as products of powers of pairwise coprime integers $c_i>1$.
Start with the list of numerators and denominators, dropping
ones. When two entries $a,b$ have gcd $g>1$, replace them
by $g,a/g,b/g$, again dropping ones. This includes merging
duplicates. Maintain the original positive integers as
nonnegative exponent vectors on the current list. The product
of the list falls by a factor $g$ at each step, so there are
at most linearly many steps in the total bit length. Exponents
for an original integer are bounded by its bit length. Gcd
computations and vector updates therefore take polynomial
time.

Using the resulting signed coordinate exponents form a matrix
$A(X)=\sum_i X_i A_i$. Expansion into prime valuations leaves
the span of the $A_i$ unchanged since the $c_i$ have disjoint
nonempty supports. For the same reason replacing their
indeterminates by the corresponding linear forms in prime
symbols preserves polynomial nonvanishing. Proposition~\ref{prop:tor}
therefore applies with these data.

Here $b$ can be found in deterministic polynomial time. To test
$b\ge j$, $0\le j\le\min(d,m)$, adjoin $m-j$ rows and $d-j$
columns with independent variables in the whole new border.
The new matrix is square. A subspace projecting nontrivially
onto the new column coordinates has full image span under the
new space. A nonzero $U$ in the old domain has image span of
dimension $m-j+\dim\sum_i A_i U$. Thus the new space has no
shrunk subspace precisely for $b\ge j$. This test is available
in deterministic polynomial time by the operator scaling
algorithm of Garg, Gurvits, Oliveira and Wigderson \cite{ggow}.

For $b>0$ introduce variable matrices $D$ of size $m$ by $b$
and $Y$ of size $b$ by $d$. Output
\[
             \begin{pmatrix}
              I_m&0&D\\
              A(X)&I_d&0\\
              0&Y&0
             \end{pmatrix}.
\]
The Schur complement gives determinant $\det(YA(X)D)$. This
polynomial is nonzero exactly when $\rho\ge b$, by row and
column selectors in one direction and the rank bound in the
other. Since $\rho\le b$, under $(\nH_p)$ it tests $a_p=b$.
For $b=0$ output the one by one matrix $(1)$.

\section{A sparse construction in the other direction}

We give the details because the sparsity and the two separate
rank guarantees are essential. An algebraic branching program
is a labelled acyclic directed graph with a source $s$ and
sink $t$. Its value is the sum over directed paths from $s$
to $t$ of the products of the labels in path order. Let
$f(x)=\det D(x)$ be the given symbolic determinant of size $n$.

\paragraph{Constructing the paths.}
Write $\det(I+tD)=\sum_{j=0}^n c_j t^j$. Logarithmic
differentiation and the geometric series for $(I+tD)^{-1}$
give
\[
  c_0=1,\qquad
  c_j=\frac1j\sum_{i=1}^j(-1)^{i-1}\Tr(D^i)c_{j-i}.
\]
Take vertices $0,\ldots,n$. From $j-i$ to $j$ insert a fresh
program for the scaled trace in this formula. For each starting
index use $i$ layers of edges labelled by entries of $D$ to
sum walks returning to that index, with a separate scalar edge
for the coefficient. The total size is polynomial. Split
affine labels into parallel paths of scalar and variable factors.
The path sum at vertex $n$ is $f$ in commuting variables.

Introduce three new variables $w,u,v$ and take the path sum
\[
                    w f(x)+u v-v u .
\]
Use a $w$ edge preceding the entire determinant part, so
that this part vanishes whenever $w$ is set to a zero matrix.
The order in the other two paths will matter. Arrange edges
in layers by padding with identity edges in a topological
ordering. Multiply all labels of each layer by a common
positive denominator, for instance the product of denominators
there. Every path acquires the same scalar factor, whose bit
length is polynomial in the size after padding.

Realize integer factors by signed path counts. A factor of
absolute value $c>0$ takes $O(1+\log c)$ vertices. Read its
binary expansion from the leading one, doubling the old path
count by two parallel edges at each step and adding a path
from the initial vertex for a one bit. Append a negative sign
when needed. Zero terms may simply be discarded. Replace
high indegrees and outdegrees by binary trees with identity
edges, retaining distinct global source and sink vertices.
The graph now has indegrees and outdegrees at most two and
edge labels of the form $\pm x$ with $x$ a variable or $1$.

\paragraph{Encoding signs and sparsity.}
Replace every such edge by its own path of length two for a
positive sign and three for a negative sign, with first label
$x$ and all other labels $1$. This removes parallel edges.
Let $T$ be the strictly upper triangular adjacency matrix in
topological order. Then
\[
     e_s^{\mathsf T}(I+T)^{-1}e_t
        =\sum_{j\ge0}(-1)^j e_s^{\mathsf T}T^j e_t
\]
is the desired signed sum, up to the common nonzero scalar.
The series terminates and the formula remains true for matrix
substitutions, with constant entries acting by scalar matrices.

Form the square matrix
\[
                  L=\begin{pmatrix}
                         I+T&e_t\\ e_s^{\mathsf T}&0
                     \end{pmatrix}
\]
and replace every constant one by the \emph{same} new variable
$z$, obtaining $M=\sum_i M_i X_i$ of size $m$.
Every nonzero entry is a single variable. The diagonal in the
upper block contributes one entry per row and column. The
border is attached to the sink row and source column, where
there are no outgoing and incoming edges respectively. Thus
there are at most three entries in any row or column.

\paragraph{Checking both ranks.}
At $z=1$ the determinant is a nonzero scalar times $w f(x)$
in commuting variables by the Schur complement. By homogeneity
$\det M$ is a nonzero polynomial exactly when $f$ is. On the
other hand substitute two by two matrices
\[
    z=I_2,\quad w=0,\quad u=E_{12},\quad v=E_{21},
         \quad x_i=0
\]
where the $E_{ij}$ are matrix units. The upper block is
invertible. The Schur complement is a nonzero scalar times
$\operatorname{diag}(1,-1)$, so the resulting block matrix is
invertible. A shrunk $U$ for $\{M_i\}$ would send
$U\otimes\Q^2$ into $(\sum_i M_i U)\otimes\Q^2$ under every
such substitution, which contradicts invertibility.

Assign distinct small rational primes different from $p$ to
the variables, obtainable by sieving in polynomial time by the
usual bound on the $j$th prime. Replace every zero entry by one
and every variable by its prime. The columns now give the
promised generators. Their exponent matrices are precisely
$M_i$, so $b=m$. At the logarithms the upper triangular block
has nonzero diagonal $\ell_{q_z}$, so $a_p\ge m-1$ regardless
of any independence conjecture. Under $(\nH_p)$ equality
$a_p=m$ holds exactly for positive instances of
$\mathrm{SD}_{\ne0}$.

\section{Necessity for the universal rank rule}

For any prime $q_0\ne p$, condition $(\nH_p)$ is equivalent
to algebraic independence over $\Q$ of the ratios
$\ell_q/\ell_{q_0}$ with $q\ne p,q_0$. Homogenize a proposed
relation or dehomogenize a homogeneous one, using
$\ell_{q_0}\ne0$. If a nonzero polynomial in finitely many
ratios vanished, use that polynomial as $f$ in the construction.
Here no size estimate is required. A branching program can
simply list its monomials. Assign $q_0$ to $z$, the numerator
primes to the original variables and fresh primes to $w,u,v$.
The generic determinant is nonzero. Dividing the logarithm
matrix by $\ell_{q_0}$ sets $z=1$ and evaluates $f$ at the
vanishing ratios. The analytic rank is then exactly $m-1$.
This contradicts the universal rule and proves
Theorem~\ref{th:pit}. Necessity here concerns that specific rule.
It does not preclude a different decision procedure.

\chapter{Places over a rational prime}

Let $K$ be a number field with Galois closure $N$,
$\Omega=\operatorname{Hom}(K,N)$ and $\Delta=\Gal(N/\Q)$.
Take $G/K$ commutative of finite type and a tuple $g$ of $m$
points over $K$ generating $\Gamma$. For $I\subseteq\Omega$
define over $N$
\[
 \begin{gathered}
 H_I=\prod_{\sigma\in I}G^\sigma,\qquad
 J_I=\big(\overline{\Z x_I}^{\,\mathrm{Zar}}\big)^0,\\
 x_I=\big((\sigma g_j)_{\sigma\in I}\big)_{j=1}^m\in H_I^m(N).
 \end{gathered}
\]
Let $\rho(I)$ be the generic matrix rank of $\Lie J_I$
using $m$ columns in $\Lie H_I$. Set $\rho(\varnothing)=0$.
Choose an embedding $N\hookrightarrow\Cp$. For a set $S$ of
places of $K$ over $p$ write $I(S)$ for the embeddings inducing
these places. Measure the dimension $a_p(S)$ of the closure
of the diagonal group in $\prod_{v\in S}G(K_v)$ over $\Q_p$.
Assume compactness at the selected places only.

\begin{thm}\label{th:places}
The computable function $\rho$ is $\Delta$-invariant and
\[
                     a_p(S)\le\rho(I(S)).
\]
Equality holds if the rank criterion of
Proposition~\ref{prop:criterion} holds for $J_{I(S)}$, or if
$G$ is affine and $(\nL_p)$ holds. Both $\rho$ on embeddings
and $a_p$ on sets of compact places are monotone submodular
functions. In fact each is the rank of a family of blocks of
rows of a single matrix over a field.
\end{thm}

\begin{proof}
Computability follows from Theorem~\ref{th:Lie}. Galois
conjugation carries the groups, points and minors to their
conjugates and hence preserves the generic ranks. Extending
the local Lie algebra from $\Q_p$ to $\Cp$ uses the splitting
\[
         K_v\otimes_{\Q_p}\Cp\simeq
         \prod_{\sigma\in I(\{v\})}\Cp.
\]
On a sufficiently divisible multiple the logarithm in each
factor is the logarithm of the conjugated point. This follows
by applying the embeddings to the local power series, or to
the limit of normalized iterates above. After also taking a
multiple in $J_{I(S)}$, the logarithm matrix lies in the
extended Lie space, with rank $a_p(S)$. This proves the
bound and the first equality criterion.

For an affine group multiply into the identity component.
Over a finite extension write its conjugate product $H_{I(S)}^0$
as the product of a vector group and a split torus. Use the
additive coordinate matrix $C$, and in the multiplicative
entries use a basis $\alpha_i$ of the generated group modulo
torsion, lifted to products of the entries. A basis is effective
by the relation procedure of Chapter~\ref{sec:effective} and
integer lattice arithmetic, since the full relation lattice
modulo torsion is saturated. Write $B_i$ for the integer
matrices of exponents of these elements. By the character test
and splitting of connected subgroups used in
Corollary~\ref{cor:mixed}, the generic and actual matrices can
be taken as
\[
      \begin{pmatrix}
       Z C\\ \sum_i X_i B_i
      \end{pmatrix},
      \qquad
      \begin{pmatrix}
       C\\ \sum_i(\log_p\alpha_i) B_i
      \end{pmatrix}.
\]
In the generic matrix $Z$ can be set to one without changing
rank by scaling the first block. Each $\alpha_i$ is a unit at
the chosen embedding. Indeed the image under any splitting
coordinate of the compact subgroup in the identity component
has bounded powers in both directions. Thus the $\log_p\alpha_i$
are rationally independent by the kernel of the logarithm on
units. Under $(\nL_p)$ they are algebraically independent over
$\Qb$, which preserves all nonzero minors after setting $Z=1$.

Finally the projection of $J_\Omega$ onto $H_I^m$ is $J_I$
by the image argument of Chapter~\ref{sec:tangent}. It is
surjective also on Lie algebras. Thus restricting one generic
matrix for $J_\Omega$ to the blocks indexed by $I$ realizes
$\rho(I)$ simultaneously for every $I$. The actual local
matrices similarly come from the set of all compact places
over $p$. If $R_I$ is the row span of the selected blocks, then
$R_{I\cup I'}=R_I+R_{I'}$ and
$R_{I\cap I'}\subseteq R_I\cap R_{I'}$. The dimension formula
gives submodularity, and inclusion gives monotonicity.
\end{proof}

\begin{cor}\label{cor:affine}
For a commutative affine group over $\Q$, put $c$ equal to
the rank of the generator matrix in the vector quotient of the
identity component after multiplication into that component.
At every compact prime,
\[
                           b+c\le 2a_p.
\]
For a torus over $K$, at any set of compact places over $p$
the integer $b_I=\nr\operatorname{span}_{\Q}\{B_i\}$ of the
preceding proof satisfies
\[
            a_p(S)\le \rho(I(S))\le b_{I(S)}
                     \le 2a_p(S).
\]
\end{cor}
\begin{proof}
For the torus assertion the coefficient matrices are rational
even after splitting the torus over a larger number field.
Apply the subspace bound and Lemma~\ref{lem:wm}. For the
assertion over $\Q$ choose the additive coordinates over $\Q$
using the quotient by the maximal torus, which is a vector
group in characteristic zero. Split the torus over a number
field. For every rational $U$, the dimension of $\A U$ is
unchanged by extension of scalars and invertible row operations
over the extension. Hence the formula for $b$ in
Corollary~\ref{cor:mixed} still applies with the $B_i$ in place
of $A_i$. The kernel of $C$ has a rational basis, so the
restricted coefficient matrices are rational and
Lemma~\ref{lem:wm} proves the claim. Passing to a multiple in
the identity component preserved the tangent space defining
$b$.
\end{proof}

For general $K$ the integer $b_I$ in this corollary is attached
to a tuple of conjugates. The next chapter compares this integer with the minimum
for a product of conjugates over a common field.

\begin{ex}
Even the additive group shows why the choice of embeddings
matters. Take $K=\Q(\sqrt2)$, $G=\Ga$, with generators
$1,\sqrt2$. Over $K$ the algebraic minimum with $K$-subgroups
is one. At an odd split prime each place gives a single
nonzero row $(1,\pm\sqrt2)$ and thus a one-dimensional
closure. At both places together the determinant of the two
rows is nonzero. At an odd inert prime both rows arise from
the same local field after scalar extension, so the single
local dimension over $\Q_p$ is two. All these dimensions are
unconditional. In particular a minimum using just the original
$K$-group, with no adjustment for the place, need not even
bound the dimension over $\Q_p$.
\end{ex}

\chapter{Rational exponent spaces over number fields}
\label{ch:avg}

The generic rank on selected embeddings uses arbitrary
coefficient vectors in an algebraic tangent space. What if
the minimizing subspace of exponents is required to be
rational, even over a number field? Simply testing all
algebraic subspaces can give the wrong answer. We give an
averaging argument that restores rationality and an additional
rank inequality across unions of places.

\section{Descent by averaging}

For a number field $E$ and a space $\mathcal M$ of $d$ by $m$
matrices over $E$, define
\[
   b_{\Q}(\mathcal M)=
        \min_{U\le\Q^m}
        \big(m-\dim_\Q U+\dim_E\mathcal M U\big).
\]
Here $\mathcal M U$ means the $E$-span of all the images.
A scalar extension of the coefficient space leaves each
term unchanged. Given $\mathcal M$ by an $E$-basis, ordinary
rational enumeration supplies only upper bounds a priori.

\begin{thm}\label{th:avg}
The integer $b_{\Q}(\mathcal M)$ and its largest minimizing
subspace are computable. In particular Poonen's minimum
with $K$-subgroups of a commutative group over any number
field $K$ and a tuple of $K$-points is computable.
\end{thm}
\begin{proof}
Let $\Sigma$ be the set of embeddings of $E$ in $\Qb$.
For $W\subseteq\Qb^m$ a $\Qb$-subspace define
\[
      f(W)=m-\dim W+
         \frac1{|\Sigma|}\sum_{\sigma\in\Sigma}
                              \dim(\mathcal M^\sigma W).
\]
All dimensions on the right are over $\Qb$, using the
extended conjugate matrix spaces. Each image dimension is
submodular on subspaces since the image span preserves
sums and maps intersections into intersections. Subtracting
dimension preserves submodularity. Thus the minimizers
of $f$ are closed under sums and intersections. The finite
list of possible dimension profiles ensures existence of a
minimum and there is a unique largest minimizer $W_*$.

An automorphism of $\Qb$ over $\Q$ permutes the embeddings
in the sum. Hence $f$ is invariant under its action on $W$.
Uniqueness now forces $W_*$ to be invariant, and rationality
follows from its reduced echelon matrix. On the scalar
extension of a rational $U$ every summand has the same
dimension as $\mathcal M U$ over $E$. It follows first
that the minimum of $f$ is at most $b_\Q(\mathcal M)$,
and then by rationality of $W_*$ that it is equal.

For effectivity, enumerate possible $\dim W$ and the list
of conjugate image dimensions. Test each list by the
minor conditions of Chapter~\ref{sec:tangent}, with one
common basis matrix for $W$ and separate coefficient
matrices for each conjugate. Exact rank can be imposed by
vanishing and nonvanishing minors. This is an algebraic
elimination problem. Compute the minimum and largest
dimension attaining it, then enumerate rational spaces of
that dimension until the required value is found. The
last assertion follows from Theorem~\ref{th:Lie} and the
two inclusions for $H_U,U_H$ in Chapter~\ref{sec:tangent}.
\end{proof}

\begin{ex}
Let $\alpha=\sqrt2$ and take the two matrices
\[
       \begin{pmatrix}1&\alpha\\0&0\end{pmatrix},
       \qquad
       \begin{pmatrix}0&0\\1&\alpha\end{pmatrix}.
\]
Over $E=\Q(\sqrt2)$ the common kernel line gives cost one.
On any nonzero rational exponent space the image span
is the whole two-dimensional target, so the rational
minimum is two. In the averaged problem the kernel line
of one conjugate has image dimension two for the other,
and its averaged cost is two. The example concerns a
matrix space. No realization of this space as a particular
algebraic group tangent space is needed for the comparison.
\end{ex}

The averaging is outside the dimension operation. Stacking
all conjugate blocks and taking the dimension of the stacked
image would give a different function, as dependencies
between the projected blocks can reduce that dimension.

\section{A third function of the selected places}

For the notation of Theorem~\ref{th:places} write $\A_I$
for the column space construction from $\Lie J_I$, and put
\[
                         \beta(I)=b_\Q(\A_I).
\]
This is the algebraic minimum for the tuple of conjugates
viewed on the product $H_I$ over a common field of definition,
using integral combinations of the original $m$ columns.
The value is independent of extension of that field by
the subspace formula. For one embedding it is exactly the
algebraic minimum over the original field $K$, since
conjugation preserves every image dimension of a rational
exponent space. For a torus it is the $b_I$ of
Corollary~\ref{cor:affine}, by the character calculation
after splitting. For the full set of embeddings it is the
minimum for restriction of scalars over $\Q$. Indeed that
group and the rational tuple on it split over $N$ into
the full conjugate product and tuple. Connected cyclic
closures commute with this scalar extension. One can see
this on affine charts by expanding the coefficients of
each vanishing relation on the rational orbit in a
rational basis of the extension field.

\begin{thm}\label{th:subavg}
The function $\beta$ on subsets of $\Omega$ is computable,
Galois invariant, monotone and submodular, with
$\beta(\varnothing)=0$. At places where the indicated
projections are compact,
\[
                     a_p(S)\le\rho(I(S))\le\beta(I(S)).
\]
If $U_I$ is the largest rational minimizing subspace for
$I$, then $I\subseteq J$ implies $U_J\subseteq U_I$.
\end{thm}
\begin{proof}
Use Theorem~\ref{th:avg} for computability. Galois invariance
is immediate for rational exponent spaces. Work over a
single field containing all embeddings. The projections
of the full tangent space onto the selected blocks give
$\A_I$, as in Theorem~\ref{th:places}. Write
$f(I,U)=\dim(\A_I U)$ and $F(I,U)=m-\dim U+f(I,U)$.
Then $\beta(I)$ is the minimum of $F(I,U)$ over rational
$U$. Monotonicity follows because each fixed-$U$ term is
monotone on $I$, and the empty case uses $U=\Q^m$. The
generic rank bound follows as in Chapter~\ref{sec:tangent}.

We claim the mixed inequality
\begin{align*}
          f(I,U)+f(J,V)\ \ge\
             & f(I\cup J,U\cap V)\\
             &{}+f(I\cap J,U+V).
\end{align*}
Put $C=I\cap J$ and $W=U\cap V$. On $C$ submodularity of
image dimension gives
\[
           f(C,U)+f(C,V)\ge f(C,W)+f(C,U+V).
\]
The difference $f(I,U)-f(C,U)$ is the dimension of the
kernel of the projection of $\A_I U$ onto $\A_C U$.
It is at least the corresponding difference with $W$ in
place of $U$, by inclusion of the kernels. The same holds
for $J,V$. Finally the kernel on $I\cup J$ over $C$ for
$W$ injects into the direct sum of the two kernels for
$I,W$ and $J,W$ by coordinate projection. Adding these
inequalities proves the claim. By the subspace dimension
formula the claim remains true for $F$.

Use minimizers $U_I,U_J$ in that inequality and bound
the right side from below by the minima for $I\cup J$ and
$I\cap J$. This proves submodularity. For $I\subseteq J$
the resulting inequality of minima is equality, so
$U_I+U_J$ minimizes at $I$. Maximality gives $U_J\subseteq U_I$.
\end{proof}

It follows that along any increasing chain of embedding sets,
the largest minimizing domain can change strictly at most
$m$ times. On intervals of constancy, the entire variation of
the minimum is the change in dimension of the projections
of one image span.

\section{Two consequences for the local bounds}

For either $R=\rho$ or $R=\beta$, transitivity of $\Delta$
on $\Omega$ gives
\begin{equation}\label{eq:average}
                R(I)\ge\frac{|I|}{|\Omega|}R(\Omega).
\end{equation}
To prove this, order the embeddings and let $d_j$ be the
successive rank increments on prefixes. For any subset $J$,
submodularity gives $R(J)\ge\sum_{j\in J}d_j$, since the
increment on adjoining $j$ to a smaller prefix can only
increase. Sum over $J=\tau I$ for all $\tau\in\Delta$.
Every embedding occurs equally often and the left side
is $|\Delta|R(I)$. Under the affine logarithm assumptions
this yields the corresponding inequality for analytic
dimensions at a prime where all places are compact. In
particular the local dimension at a place of local degree
$f$ is then at least the ceiling of $f$ times the simultaneous
dimension divided by $[K:\Q]$.

For affine groups there is also a comparison within a single
embedding set. Use the additive matrix $C$ and multiplicative
exponent matrices $B_i$ of Theorem~\ref{th:places}. Write
$B(X)=\sum_i X_iB_i$, $t=\rank B(X)$ and $c=\rank C$.
Then unconditionally
\begin{equation}\label{eq:affavg}
               \beta(I)\le\rho(I)+t\le 2\rho(I).
\end{equation}
Choose a rational specialization $B_*$ simultaneously of
rank $t$ and giving rank $\rho(I)$ on stacking $C$ above
it. Nonempty Zariski open conditions over a number field
have a common rational tuple here because the rationals are
infinite and a nonzero polynomial cannot vanish at every
rational tuple. Set $U=\ker_\Q B_*$. For each $i$ one has
$B_i U\subseteq\im B_*$. Indeed put $B_*$ in identity-block
form of rank $t$. The coefficients of degree one in the
$(t+1)$-minors of $B_*+z B_i$ obtained by adjoining one
row and column to the identity block are the corresponding
entries of the remaining lower right block. Every such
minor vanishes, forcing that block to be zero. If the
kernel or the cokernel is trivial the inclusion holds
directly. Thus
\[
 \begin{aligned}
    \beta(I)&\le t+\dim C U+\dim\sum_i B_i U\\
             &\le t+(\rho(I)-t)+t=\rho(I)+t.
 \end{aligned}
\]
Here the dimension of $CU$ is taken after scalar extension.
The argument works even when the kernel of the additive
matrix is not rational.

At a compact set of places the further unconditional bound
$\beta(I)\le 3a_p(S)$ follows by minimizing the torus part
alone. Indeed $\beta(I)\le c+\nr\operatorname{span}_\Q\{B_i\}$,
and the torus term is at most twice the actual multiplicative
rank by Lemma~\ref{lem:wm}. Each block rank is at most the
actual stacked rank. For a torus alone the sharper factor
two is already available, and over $\Q$ the additive quotient
has rational coordinates giving Corollary~\ref{cor:affine}.

\chapter{Frobenius and the whole table of dimensions}
\label{ch:frob}

Exclude a finite computable set $B$ of rational primes, including
those ramifying in $N$, so that all generators lie in compact
subgroups at all remaining finite places. To obtain such a set
spread out a separated finite type group model with the group
maps and the generator sections. Only finitely many coefficients
and chart identities are involved. One can invert additional
primes to ensure the covers and identities hold, by clearing
denominators in ideal membership certificates over the generic
field. Equivalently test the finitely presented conditions by
elimination on each chart and exclude the finitely many primes
in the bad constructible loci on the base. Integral points in
the resulting local groups are compact. Indeed every section
over the valuation ring factors through an affine chart
containing the image of the closed point, and the integral
points of each affine chart form a closed subset of a finite
power of a compact ring.

For $\tau\in\Delta$ let $I_1,\ldots,I_h$ be the cycles on
$\Omega$. Record their lengths and the value
\[
             \rho\Big(\bigcup_{j\in J} I_j\Big)
             \qquad (J\subseteq\{1,\ldots,h\}).
\]
Call this table $T(\tau)$, taken up to simultaneous relabelling
of the cycles. It is constant under conjugation and under
replacement by any other generator of $\langle\tau\rangle$.
It is computable by the preceding section.

\begin{thm}\label{th:frob}
For $p\notin B$ the table of residue degrees and rank bounds
at all unions of places equals $T(\operatorname{Frob}_p)$.
The natural density among rational primes of each table $T$ is
\[
        \delta_T=
          \frac{|\{\tau\in\Delta:T(\tau)=T\}|}{|\Delta|}.
\]
If $G$ is affine and $(\nL_p)$ holds at all the primes in
question, these assertions hold for the actual analytic
dimensions. Under $(\nR)$ for subfields of $N$, each table
with $\delta_T>0$ occurs outside $B$ at a prime at most
\begin{equation}\label{eq:prime}
 C_n\bigg(1+\log|\operatorname{disc}N|+
                        \sum_{q\in B}\log q\bigg)^2,\qquad
                         n=[N:\Q],
\end{equation}
with an effective constant depending only on $n$.
\end{thm}

\begin{proof}
At an unramified prime, the decomposition group is generated
by Frobenius, its orbits give the places and the orbit lengths
are their residue degrees. Theorem~\ref{th:places} now applies,
and the density formula is Chebotarev's theorem \cite{cft}. The splitting
field used for the matrix calculation of a torus need not enter
the group controlling this distribution.

For the quantitative claim choose representatives $D$ of the
conjugacy classes of cyclic subgroups of $\Delta$. Let
$\chi_D$ count fixed cosets in $\Delta/D$. The $\chi_D$ form
a rational basis of the rational class functions constant on
generators of each cyclic subgroup. Indeed evaluation at chosen
generators gives a triangular matrix in order of subgroup size.
A fixed coset requires containment in a conjugate of $D$, and
the diagonal is positive. The inverse matrix has coefficients
bounded effectively in terms of $n$ alone, for its entries are
ratios of integer determinants with numerator bounded in terms
of $n$ and nonzero denominator. Thus the indicator of $T$
is a linear combination $\sum c_D\chi_D$ with $c_D=O_n(1)$.
Averaging over $\Delta$ gives $\sum c_D=\delta_T$ by
transitivity of each coset action.

For $E=N^D$ let $\Lambda_E$ be the von Mangoldt function on
ideals, supported on prime powers and giving $\log\operatorname{N}
\mathfrak p$ on powers of $\mathfrak p$. For $X\ge3$, the
first smoothed estimate of Greni\'e and Molteni
\cite[Theorem~1.1]{gm}, divided by $X$, gives under $(\nR)$
\[
 \sum_{\operatorname{N}\mathfrak a\le X}
 \bigg(1-\frac{\operatorname{N}\mathfrak a}{X}\bigg)
                         \Lambda_E(\mathfrak a)
  =\frac X2+
    O_n\big(\sqrt X(1+\log|\operatorname{disc}N|+\log X)\big).
\]
Here the tower discriminant formula bounds the discriminant
of $E$ and the cited result includes $E=\Q$. Removing norms
$q^j$ with $j\ge2$ costs $O_n(\sqrt X\log X)$, since $q\le
\sqrt X$ and each prime ideal above $q$ contributes at most
$\log X$ in total. The remaining sum counts degree-one primes,
with total weight $(1-q/X)\log q$ for each such ideal.
Discard $q\in B$ at additional cost $O_n(\sum_{q\in B}\log q)$.
For all remaining $q$ the number of degree-one primes is
$\chi_D(\operatorname{Frob}_q)$.

Take the indicated linear combination. With
$L=1+\log|\operatorname{disc}N|+\sum_{q\in B}\log q$, the
weighted count for $T$ outside $B$ is
\[
           \delta_T X/2+O_n\big(\sqrt X(L+\log X)+L\big).
\]
For an attained table $\delta_T\ge1/n$. At $X=C_n L^2$
the error divided by $X$ tends to zero uniformly in $L\ge1$
as $C_n$ grows, since $\log L/L$ is bounded. Positivity gives
\eqref{eq:prime}.
\end{proof}

\section{Equal local degrees, unequal dimensions}

Let $K=\Q(i,\sqrt2)$ and generate a subgroup of $\Gm(K)$ by
$\alpha=3+\sqrt2$ and $\beta=3-\sqrt2$. Exclude $2$ and $7$.
At a place restricting to a split prime of $\Q(\sqrt2)$ the
two numbers are both in $\Q_p$, with nonzero logarithms.
The local dimension is one. At a prime inert in that quadratic
subfield the local matrix contains both rows
\[
       \begin{pmatrix}
          \log_p\alpha&\log_p\beta\\
          \log_p\beta&\log_p\alpha
       \end{pmatrix}.
\]
Its determinant is $\log_p(7)\log_p(\alpha/\beta)\ne0$,
since both arguments are units and neither is a root of unity.
The same two rows occur for the union of all places at every
admissible prime. The full dimension is always two. The local
data are unconditional.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$p\bmod8$& Degrees & Individual dimensions & Density\\
\midrule
$1$ & $1,1,1,1$ & $1,1,1,1$ & $1/4$\\
$7$ & $2,2$ & $1,1$ & $1/4$\\
$3,5$ & $2,2$ & $2,2$ & $1/2$\\
\bottomrule
\end{tabular}
\end{center}
For the first row, a union has dimension two exactly when both
restrictions to the quadratic subfield occur among the selected
embeddings. This illustrates the extra information in the table
of all unions.

\chapter{Congruence growth and exact fibres}
\label{ch:finite}

The dimension of an analytic closure describes the eventual
rate of growth of its finite images. Keeping track of the
finite quotients also records the index lost in passing to a
principal-unit subgroup. We give formulas with unequal precision
in different coordinates, allowing a finite collection of
rational primes and different precision schedules at each.
They provide a second interpretation of the row ranks in the
Frobenius tables.

\section{A lattice index with unequal precisions}

Let $A$ be a $d$ by $m$ matrix over $\Z_p$. For
$J\subseteq\{1,\ldots,d\}$ define
\[
  \delta_A(J)=\min_{|I|=|J|}
           v_p\big(\det A_{J,I}\big).
\]
Use $v_p(0)=+\infty$, minimum of an empty collection
$+\infty$, and $\delta_A(\varnothing)=0$. Thus finite values
occur exactly on independent sets of rows over $\Q_p$.
For nonnegative integers $n_i$ write
\[
       D(n)=\bigoplus_{i=1}^d p^{n_i}\Z_p e_i,
          \qquad L=A\Z_p^m.
\]
The sum $L+D(n)$ has full rank regardless of the rank of $L$.

\begin{thm}\label{th:lattice}
The order of the image of $L$ modulo $D(n)$ is $p^{F_A(n)}$
where
\begin{equation}\label{eq:tropic}
       F_A(n)=\max_{J}\left(\sum_{i\in J}n_i-\delta_A(J)\right).
\end{equation}
The same image is obtained by integer coefficients on the
columns. A target $y\in\Z_p^d$ belongs to it modulo $D(n)$
if and only if the value of $F_A(n)$ does not change when $y$
is appended as a column.
\end{thm}
\begin{proof}
The index of the lattice generated by the columns of
$[\,A\ \operatorname{diag}(p^{n_i})\,]$ in $\Z_p^d$
is the reciprocal normalized absolute value of the ideal of
its maximal minors. Indeed Smith reduction over the discrete
valuation ring changes neither this index nor the ideal.
In diagonal form the product of the nonzero elementary
divisors computes both. Expanding a maximal minor along its
diagonal columns gives, up to sign,
\[
        \left(\prod_{i\notin J}p^{n_i}\right)
                              \det A_{J,I}
\]
for some $J,I$ as above, and every such expression occurs.
The index exponent is thus the minimum of
$\sum_{i\notin J}n_i+\delta_A(J)$. Subtract it from the
exponent $\sum n_i$ for $D(n)$ to obtain \eqref{eq:tropic}.
Integer vectors are dense in $\Z_p^m$, which gives equality
of images in the finite discrete quotient. Appending $y$
can only enlarge the image, and equal orders characterize
equality of the two finite subgroups.
\end{proof}

When all precisions are $N$ and the nonzero elementary
divisors of $A$ have valuations
$\beta_1\le\cdots\le\beta_l$, the formula becomes
\begin{equation}\label{eq:smith}
           F_A(N,\ldots,N)=
                     \sum_{j=1}^{l}\max(0,N-\beta_j).
\end{equation}
This follows immediately by reducing $A$ to Smith form,
since $\operatorname{GL}_d(\Z_p)$ preserves $p^N\Z_p^d$.
In particular the increment from $N$ to $N+1$ counts the
$\beta_j\le N$. If an upper bound for $l$ is known, an
increment reaching that bound certifies the exact rank and
determines all later increments. Equality at a smaller
increment, even for a long interval, gives no such guarantee.

\begin{ex}
Take $A$ diagonal with entries $p$ and $p^k$ for $k\ge2$.
For $1\le N\le k$ the image has size $p^{N-1}$, as for a
single nonzero entry $p$. Only at precision $k+1$ does the
second direction appear. For odd $p$ a rational torus example
is given by the two generators $(1+p,1)$ and
$(1,1+p^k)$. The logarithm of $1+p^j$ has valuation $j$ for
$j\ge1$, so the example occurs with genuine rational data.
At $2$ use $1+4$ and $1+2^k$ with $k>2$.
\end{ex}

\section{Rank data from growth}

Let $w_i$ be nonnegative integer weights and let $c_i$ be
nonnegative integer offsets. For $n_i(N)=Nw_i+c_i$ put
\[
  \lambda_A(w)=\max_{\delta_A(J)<\infty}\sum_{i\in J}w_i .
\]
For sufficiently large $N$ the right side of
\eqref{eq:tropic} is $N\lambda_A(w)+C_A(w,c)$, with
\[
 C_A(w,c)=\max_{\substack{J\ {\rm independent}\\
                 \sum_{i\in J} w_i=\lambda_A(w)}}
              \left(\sum_{i\in J}c_i-\delta_A(J)\right).
\]
Indeed there are only finitely many affine functions in the
maximum. Given the finite costs and the list of independent
sets, the last possible crossing with a line of smaller slope
is computable by rational arithmetic. The weights need not
be distinct.

There is a useful expression for the slope requiring only
ranks. Order the rows by nonincreasing weights and put
$w_{d+1}=0$. Let $R_j$ denote the rank of the first $j$ rows.
Then
\begin{equation}\label{eq:greedy}
                \lambda_A(w)=
          \sum_{j=1}^d(w_j-w_{j+1})R_j .
\end{equation}
For any independent $J$ the corresponding weighted sum is
the same expression with $|J\cap[1,j]|$ replacing $R_j$,
by telescoping. Each count is at most $R_j$. Greedily take
a row whenever it is independent of those previously taken.
The chosen rows form a basis of each prefix as it is passed,
attaining all these bounds at once. This proves the formula,
including zero weights.

Thus along rays the first-order growth uses only the linear
rank function. Intercepts see the valuations of determinants.
For example, for
\[
                     A=\begin{pmatrix}1&0\\1&p^k\end{pmatrix}
\]
one obtains $F_A(n_1,n_2)=\max\{n_1,n_2,n_1+n_2-k\}$.
The two rows remain independent for every finite $k$ but
the transition between the three regions moves with $k$.

\section{One simultaneous reduction}

For a finite nonempty set $P$ let $g_j$ be tuples of units
in $\prod_{p\in P}(\Z_p^\times)^{d_p}$. Different dimensions
$d_p$ and even different local coordinates are allowed. The
same integer exponent vector is used in all factors. Write
$g^a=\prod_j g_j^{a_j}$ and put
\[
         b_p=\begin{cases}
              1 & p\ne2,\\
              2 & p=2 .
             \end{cases}
\]
The quotient by $1+p^{b_p}\Z_p$ retains the full local torsion
factor. Let $\Lambda\subseteq\Z^m$ be the kernel of the
simultaneous reduction map at these initial precisions and put
$h_0=[\Z^m:\Lambda]$. Choose a lattice basis
$a^{(1)},\ldots,a^{(m)}$ of $\Lambda$. For each $p$ form the
matrix $A_p$ whose $j$th column is the logarithm of the local
component of $g^{a^{(j)}}$.

\begin{thm}\label{th:finite}
At coordinate precisions $n_{pi}\ge b_p$ the order of the
simultaneous image of $\Z^m$ is
\begin{equation}\label{eq:count}
                h_0 \prod_{p\in P}p^{F_{A_p}(n_p)}.
\end{equation}
Within any fixed initial residue class of the image, translate
by one representative $g^a$. The closure of the translated
fibre, in logarithmic coordinates, is exactly
$\prod_{p\in P}A_p\Z_p^m$. Membership to a specified precision
is tested by Theorem~\ref{th:lattice} after this translation.
\end{thm}
\begin{proof}
All initial fibres are translates of the kernel image. On
that image the logarithm is an isometry onto an additive
group for the principal units in question. In particular,
two such units agree modulo $p^n$ exactly when their
logarithms agree modulo $p^n$, for $n\ge b_p$. After choosing
the lattice basis of $\Lambda$ the coefficients can run
through $\Z^m$. They are dense in $\prod_p\Z_p^m$ by the
Chinese remainder theorem. The continuous image of this
compact product is the product of the local lattices, so the
closure assertion follows. Reduction in finite quotients
and Theorem~\ref{th:lattice} give \eqref{eq:count}.
\end{proof}

If the $g_j$ are specified by positive rational coordinates,
the lattice $\Lambda$ is obtained by finite group arithmetic
and integer kernel computation. The orders for any finite
precisions can be computed by modular arithmetic alone.
To compute all the affine regions in \eqref{eq:tropic} from
one finite calculation, one needs to distinguish the
identically infinite costs from high finite ones. For rational
coordinates under $(\nH_p)$, each row rank is the corresponding
symbolic rank. Thus one knows exactly which costs are finite,
and one computes them by increasing precision for all the
minors in parallel. A nonempty family of minors with at least
one nonzero member yields its minimum valuation as soon as
a nonzero residue is seen at a common precision. This gives
a terminating algorithm for the whole function in that case.

No such hypothesis is needed to use a supplied certificate
for all row ranks, or to compute a fixed finite quotient.
For uniform precision alone it suffices to know the full
rank, since \eqref{eq:smith} determines the largest required
precision by waiting for the increment to reach that rank.
The finite-index change from the original generators to the
chosen lattice basis preserves every row rank over $\Q_p$.

\section{Examples of coupled and uncoupled factors}

For a single generator $2$ at $3$ and $5$, the initial order
is $h_0=\operatorname{lcm}(2,4)=4$ and $\Lambda=4\Z$.
The representative $2^4$ has logarithm of valuation one at
both primes. Thus for $n,m\ge1$ the image modulo $3^n$ and
$5^m$ has order
\[
                     4\cdot 3^{n-1}5^{m-1}.
\]
The product of the individual images has twice this order.
The missing factor is already visible at the initial level.
In contrast for a single generator $6$ at $5$ and $7$,
the initial orders are one and two. Here $\Lambda=2\Z$ and
$6^2-1=35$ has valuation one at both places. Every pair of
individually attainable residues is simultaneously attainable
at every precision.

More generally the index of the simultaneous image in the
product of the individual images stabilizes at a finite value,
but need not do so immediately at the initial level. For each
$p$ let $L_p'$ be the logarithm lattice formed using the kernel
of the initial reduction only at $p$. It contains $L_p=A_p\Z_p^m$,
with finite index because $\Lambda$ has finite index in each
individual kernel. If $h_p$ denotes the initial order at $p$,
the eventual index is
\begin{equation}\label{eq:coupled}
                \frac{\prod_p h_p}{h_0}
                       \prod_p[L_p':L_p].
\end{equation}
To see stabilization, for a nested pair $L\subseteq L'$
with finite index, the intersections of $p^N\Z_p^d$ with
$L'$ eventually lie in $L$, since $L$ is open in $L'$.
Then the reduced images have index $[L':L]$. The same proof
works when the minimum precision tends to infinity.

For a concrete delay take the generator $2$ at $3$ and $7$.
The initial orders are two and three. They are coprime,
hence the initial simultaneous quotient is the whole product.
The common kernel has generator six. At $3$ the valuation
of $2^6-1=63$ is two, whereas that of $2^2-1$ is one.
Thus a factor three is lost at the next precision. At $7$
both $2^3-1$ and $2^6-1$ have valuation one. The eventual
index in \eqref{eq:coupled} is three. For instance no power
can match $2^2$ modulo $9$ and $1$ modulo $7$ because the
required exponents are two modulo six and zero modulo three.

\section{Blocks of places and Frobenius}

Return to $G/K$ with specified compact places over a rational
prime $p$. For each local Lie algebra choose a $\Q_p$-basis
and a sufficiently small additive lattice identified with
$\Z_p^{d_v}$ by a logarithm chart. Shrink it if necessary so
its inverse logarithm defines a subgroup. Intersect the
generated group with the product of these subgroups. The
preimage in $\Z^m$ has finite index. For its lattice basis
the logarithm matrices constitute one stacked matrix $A$
over $\Z_p$. Quotients by the smaller logarithm lattices
$p^{n_v}\Z_p^{d_v}$ now satisfy the same index calculation
with an initial finite factor. Commutativity ensures that all
these quotients are group quotients.

Give all rows belonging to the same place weight $w_v$.
For distinct positive weights $u_1>\cdots>u_k>0$ put
$u_{k+1}=0$ and $S_j=\{v:w_v\ge u_j\}$. Formula~\eqref{eq:greedy}
becomes
\begin{equation}\label{eq:blockslope}
           \lambda_A(w)=
                \sum_{j=1}^k (u_j-u_{j+1})a_p(S_j).
\end{equation}
The initial finite factor contributes only a constant to
the base-$p$ logarithm of the order. Changing the chart or
lattice within any place leaves \eqref{eq:blockslope} unchanged,
because the rank of a union of complete blocks is intrinsic.
Conversely zero-one weights recover every $a_p(S)$ as a
slope. This is a precise equivalence between the table of all
unions and the growth rates for every blockwise weighting.

For example, prescribe weights by residue degree, $w_v=f_v$.
Outside the finite set of Chapter~\ref{ch:frob} the sorting and the nested
unions then depend only on the Frobenius table. Replacing
$a_p(S_j)$ by $\rho(I(S_j))$ gives an unconditional upper
bound for the slope, with a computable distribution over
rational primes. If $G$ is affine and the logarithm hypotheses
hold, this is the exact distribution of the slopes. Individual
intercepts generally contain information outside the table.
Already for a rational generator $u$ the valuation of
$u^{p-1}-1$ at an odd prime may shift the first visible
increment. We draw no distributional conclusion for such
intercepts.

\chapter{Rational points in a simultaneous closure}
\label{sec:rational}

Change the invariant once more. Let $P$ be a finite nonempty
set of rational primes. For $\Gamma\subseteq(\Q_{>0}^{\times})^d$
finitely generated by $g_j$ whose entries are units at every
$p\in P$, put
\[
 C_P=\left\{y\in(\Q_{>0}^{\times})^d:
          (y)_{p\in P}\in
     \overline{\{(g)_{p\in P}:g\in\Gamma\}}
          \subseteq\prod_{p\in P}(\Q_p^\times)^d\right\}.
\]
A single sequence of integer exponent vectors must work at
all selected primes. We consider the abstract rank of $C_P$.
This differs from the analytic dimension at a place.

Let $q_1,\ldots,q_s$ be the full prime support of the
generators. This time put the prime exponents of each $g_j$
in a separate $d$ by $s$ matrix $D_j$. With $X$ the column of
$s$ independent variables, write
\[
\begin{aligned}
 W(X)&=\operatorname{span}_{\Q(X)}\{D_jX:1\le j\le m\},
                       &r&=\dim_{\Q(X)}W(X),\\
 E&=\Q^d\cap W(X), &e&=\dim_\Q E,\\
 \mathcal S&=\{D\in\Mat_{d,s}(\Q):DX\in W(X)\},
                       &t&=\dim_\Q\mathcal S.
\end{aligned}
\]
These rational spaces are computable. For $E$ or $\mathcal S$,
adjoin the indicated column to $(D_jX)_j$ and compare
coefficients of the $(r+1)$-minors with zero. All conditions
are linear in the unknowns. In this notation $r=\rho$.

\begin{thm}\label{th:rank}
Assume $(\nH_p)$ for $p\in P$. Each local dimension equals $r$.
Membership in $C_P$ is decidable, and the following alternatives
are effective.
\begin{enumerate}
\item If $E\ne0$, then $C_P$ has infinite rank.
\item If $E=0$, then $C_P$ is finitely generated, generators
are computable and
\[
                 \rank_\Z C_P=t\le\binom{r+1}{2}.
\]
\end{enumerate}
More generally restrict to rational points supported on the
$q_i$ and on any $u$ additional primes outside $P$. The rank
of this restricted group is
\begin{equation}\label{eq:rankmore}
             t+ue\ \le\ (s+u)e+\binom{r-e+1}{2}.
\end{equation}
The finite-rank bound is sharp for every $r\ge1$ and every
finite nonempty $P$, with just $r$ generators of $\Gamma$.
\end{thm}

\section{From formal logarithms to a finite test}

Write a candidate $y$ with unit coordinates at $P$ as the
formal column
\[
                      D X+\sum_{q}v_q X_q .
\]
Here $D$ is integral, and the finite sum records the other
prime exponents in integral vectors $v_q$. Define $B$ in the
group of positive rational $P$-units in $d$ coordinates by
\begin{equation}\label{eq:formal}
           D\in\mathcal S,\qquad v_q\in E\ \text{for all }q.
\end{equation}
This use of $B$ is local to the present section.
Under $(\nH_p)$ the Lie span at $p$ has dimension $r$.
A candidate logarithm belongs to that span precisely when
\eqref{eq:formal} holds. Indeed the augmented minors in all
prime variables are homogeneous and linear in the extra column.
Vanishing at the logarithms implies polynomial vanishing.
Equating coefficients of the fresh variables gives the tests
on $v_q$, and their constant term gives the one on $D$.
The converse just evaluates the identities. In particular
$C_P\subseteq B$ by continuity of logarithm and compactness
of the unit groups.

The next argument only needs one nonvanishing $r$-minor at
each selected prime for the sufficiency part. If $r=0$, all
generators and all members of $B$ are the identity and the
result follows immediately. For $r>0$ choose $r$ columns and
rows giving a symbolically nonzero determinant. At each
$p\in P$ let $k_p\ge0$ be the valuation of this determinant
evaluated at the logarithms. These integers are computable
by increasing precision under the hypothesis. Let $h$ be the
least common multiple of $p-1$ for odd $p\in P$ and of $2$
when $2\in P$. Put
\[
      N_0=h\prod_{p\in P}p^{k_p},\qquad
      f_p=\max\{2,k_p+\operatorname{ord}_p h\}.
\]
Then
\begin{equation}\label{eq:sand}
                 B^{N_0}\subseteq C_P\subseteq B.
\end{equation}
In fact, for $y\in B$, Cramer's rule applied to the chosen
minor expresses $\log_p y$ in the chosen column basis with
coefficients in $p^{-k_p}\Z_p$. All logarithm entries are
integral. The coefficients for $N_0\log_p y$ are therefore in
$h\Z_p$. Approximate them at every $p\in P$ simultaneously
by a common sequence of vectors in $h\Z^r$, using the Chinese
remainder theorem after dividing by $h$. All approximating
products and $y^{N_0}$ are in the principal units at odd primes
and in $1+4\Z_2$ at $2$, coordinatewise. Logarithm is a
homeomorphism onto the corresponding additive ideal there.
This proves the first inclusion.

To test membership after \eqref{eq:formal}, reduce $y$ in
the finite group
\[
           \prod_{p\in P}
              \big((\Z/p^{f_p}\Z)^\times\big)^d
\]
and test inclusion in the subgroup generated by the simultaneous
reductions of the $g_j$. Necessity follows by continuity.
For sufficiency divide by a \emph{single} matching element of
$\Gamma$. The quotient still satisfies \eqref{eq:formal},
has logarithms of valuation at least $f_p$ and lies in the
subgroups where logarithm is injective. The same minor
calculation now gives coefficients in $h\Z_p$ without taking
a power. The approximation proves membership. Using one
finite product keeps track of torsion conditions which may
couple different primes.

For instance, take $P=\{3,5\}$, $d=1$ and generator $2$.
The point $7$ lies in the individual closures at both primes.
Indeed $2$ has order two modulo $3$ and four modulo $5$, and
$2^2-1$ and $2^4-1$ have valuation one at $3$ and $5$
respectively. The principal-unit logarithms therefore give
the full individual unit groups. But $7$ requires even
exponents modulo $3$ and exponents congruent to one modulo
four at $5$. It is excluded from $C_P$. This computation
requires no logarithm hypothesis.

\section{The rank bound}

On a prescribed finite support as in the theorem, $B$ is the
integer lattice in $\mathcal S\oplus E^u$ by unique
factorization. Its rank is $t+ue$. By \eqref{eq:sand} this
is also the rank for $C_P$ on that support. Compute generators
by taking a lattice basis of the intersection of the rational
space with the integer lattice, raising its members to $N_0$,
and adjoining the representatives modulo these powers which
pass the finite test. If $e>0$ and $v\ne0$ is integral in $E$,
the points $(q^{N_0 v_i})_{i=1}^d$ at distinct fresh primes
are independent members of $C_P$. If $e=0$, there are no
fresh primes in $B$. This proves the dichotomy.

We give a direct linear-algebra proof of the bound, reserving
the classification theorem for the equality case. For any
rational space $\mathcal T$ of maps $\Q^s\to V$ let
$\mathcal T X$ mean the $\Q(X)$-span of their values at $X$.
\begin{lem}\label{lem:triangle}
If $\dim_{\Q(X)}\mathcal T X=l$ and $\mathcal T X$ contains
no nonzero constant vector in $V$, then
$\dim_\Q\mathcal T\le l(l+1)/2$.
\end{lem}
\begin{proof}
For $l=0$ every matrix vanishes. Otherwise choose a rational
point $x_0$ with $\dim\mathcal T x_0=l$ and let
$\mathcal V=\{D\in\mathcal T:D x_0=0\}$. For any $D\in\mathcal V$
and rational $x$, $D x$ belongs to $\mathcal T(x_0+z x)$
for $z\ne0$ by division by $z$. Every augmented $(l+1)$-minor
therefore vanishes also at $z=0$, where the original span
has dimension $l$. This shows $D x\in\mathcal T x_0$.
Consequently $\mathcal V X$ is in the intersection of
$\mathcal T X$ with the scalar extension of $\mathcal T x_0$.
The intersection has dimension at most $l-1$, since equality
with $l$ would make $\mathcal T X$ a nonzero constant space.
By induction
\[
           \dim\mathcal T=l+\dim\mathcal V
                 \le l+\binom l2=\binom{l+1}2 .
\]
\end{proof}

Apply the lemma to the image of $\mathcal S$ after projecting
the target onto $\Q^d/E$. Its generic evaluation is the image
of $W(X)$ because all $D_j$ belong to $\mathcal S$. That image
has dimension $r-e$ and contains no nonzero constant vector.
Indeed a constant lift would differ from a vector of $W(X)$
by a member of $E\otimes\Q(X)$, already in $W(X)$. The kernel
of projection on $\mathcal S$ is all maps to $E$, of dimension
$se$. Adding its dimension gives \eqref{eq:rankmore}.

\section{Classification at equality}

Suppose $E=0$, $r>1$, $t=\binom{r+1}{2}$. Let $U\subseteq\Q^d$
be the span of all images of the maps in $\mathcal S$, and
$K_0\subseteq\Q^s$ their common kernel.
\begin{prop}\label{prop:class}
One has $\dim U=\dim(\Q^s/K_0)=r+1$. In suitable rational
bases on this quotient and on $U$, the induced space
$\mathcal S$ consists of all skew-symmetric matrices of size
$r+1$. Moreover the algebraic bound of the finitely generated
group $C_P$ in $\Gm^d$ equals $r+1$ under the hypotheses of
Theorem~\ref{th:rank}.
\end{prop}
\begin{proof}
Consider the space of transposed evaluations
\[
   \{\operatorname{ev}_x^*: U^*\to\mathcal S^*:
                    x\in\Q^s\},\qquad
        \operatorname{ev}_x(D)=D x .
\]
Its upper rank is $r$. Its common kernel is zero by the
definition of $U$ and its images span $\mathcal S^*$ since
only the zero matrix vanishes at every $x$. Restriction to a
fixed hyperplane in $U^*$ preserves upper rank. Otherwise
the generic kernel of $\operatorname{ev}_X^*$ would be
contained in that hyperplane after extension of scalars,
putting its constant annihilator line in $W(X)$, contrary
to $E=0$. These are the semi-primitivity conditions of
\cite[\S\S2--3]{atkinson}. The equality case of Atkinson's
theorem as stated there gives $\dim U=r+1$ and equivalence
of the transposed evaluation space to the maps $z\mapsto
w\wedge z$ on a space of dimension $r+1$, as $w$ varies.
The parameter $x$ modulo $K_0$ identifies linearly with $w$.
Pairing with dual exterior-square elements gives all alternating
bilinear forms in $w,z$, proving the first assertion.

For the last assertion use an abstract lattice basis of $C_P$,
whose exponent matrices span $\mathcal S$ by \eqref{eq:sand}.
The domain in \eqref{eq:min} identifies with $\mathcal S$
and the image span of a subspace $\mathcal V$ is the span
of the images of its matrices, by taking the prime columns.
If this span has dimension $j$, then $\dim\mathcal V\le
\binom j2$. Indeed every alternating form in this subspace
vanishes in either argument on the annihilator of the image
span, and so descends to a $j$-dimensional quotient. Thus the
minimum is at least
\[
        \min_{0\le j\le r+1}
                \left(\binom{r+1}{2}-\binom j2+j\right)
                    =r+1 .
\]
The endpoints suffice by concavity and $r\ge2$. Taking the
whole domain gives equality.
\end{proof}

\section{A full lattice from few generators}

Fix $r\ge1$, set $d=r+1$ and choose distinct primes
$q_1,\ldots,q_d$ outside $P$. Require all to be one modulo
each selected odd prime and one modulo four if $2\in P$.
For $q_1$ require in addition
\[
   \begin{aligned}
   q_1&\equiv1+p\pmod{p^2} &&(p\in P,\ p\ne2),\\
   q_1&\equiv5\pmod8 &&(2\in P).
   \end{aligned}
\]
These conditions are possible by the Chinese remainder theorem
and Dirichlet's theorem. For $j=2,\ldots,d$ take the generator
with $q_j$ in coordinate one, $q_1^{-1}$ in coordinate $j$
and ones elsewhere. The formal columns are $X_j e_1-X_1 e_j$,
spanning $X^\perp$. The constant part is zero. Membership in
$\mathcal S$ is exactly $X^{\mathsf T}D X=0$, or skew-symmetry.

In fact the entire lattice of integral skew-symmetric matrices
is in $C_P$ unconditionally. At each $p$ put $z_i=\log_p q_i$.
For such a $D$ the coefficients expressing $Dz$ in the given
columns are $-(Dz)_j/z_1$ for $j\ge2$. These belong to $\Z_p$
since $z_1$ has the minimum allowed valuation, one at odd
primes and two at $2$. The first coordinate agrees because
$z^{\mathsf T}Dz=0$. All units in question have trivial
torsion component. Simultaneous integer approximation of the
coefficients proves the inclusion.

Under the hypotheses of Theorem~\ref{th:rank}, the formal test
proves the opposite inclusion and hence sharpness. The
generating group has analytic dimension $r$ at each selected
prime already without those hypotheses, by the independent
last $r$ rows. Its own bound is $r$ since it has $r$
generators. For $r>1$ Proposition~\ref{prop:class} thus exhibits
an increase in the algebraic bound upon adjoining the rational
points of the simultaneous closure, although the local
closures themselves do not change.

\chapter{Real and finite places together}
\label{ch:real}

A real component changes the problem even for a split torus.
The logarithm now takes values in a real vector group, with
integer coefficients that need not fill a compact lattice.
A direction can be dense in the real topology while being
constrained at every finite place. We separate the discrete
part of the real closure from its vector part and use the
finite-place calculation on the latter.

Throughout the chapter $g_1,\ldots,g_m$ have positive rational
coordinates. We may take them to be a basis of the abstract
group $\Gamma$ by Smith reduction on the prime exponents.
Write $L$ for the $d$ by $m$ matrix of real logarithms.
For a finite set $P$ assume all coordinates are units there.
The case $P=\varnothing$ is allowed. Put
\[
 \begin{aligned}
    D&=\operatorname{row}_{\R}(L)\cap\Z^m,\\
    V_0&=\{x\in\R^m:\lambda x=0\text{ for every }\lambda\in D\},\\
    U&=V_0\cap\Z^m,\qquad V=L V_0,\qquad
    \tau=\rank_\Z D.
 \end{aligned}
\]
Elements of $D$ are treated as row vectors. The additional
arithmetic input used for the effective real conclusions is
the following real counterpart of homogeneous independence.
\begin{description}[leftmargin=3.9em,labelwidth=3.4em,labelsep=.5em]
\item[$(\nH_\infty)$] No nonzero rational homogeneous
polynomial vanishes on real logarithms of a finite list of
distinct primes.
\end{description}
This follows from the Schanuel assertion in
\cite[Theorem~1.1]{oaireal} applied to real logarithms, since
these are rationally independent with algebraic exponentials.
We use the implication only. No real independence hypothesis
is needed to describe the closure in terms of the actual $L$.

\section{The integer rows}

Here is the elementary separation fact behind the calculation.
For a real matrix $L$ define $H=\overline{L\Z^m}$ with its
ordinary Euclidean topology. Then
\begin{equation}\label{eq:realdual}
 H=\big\{ y\in\R^d: \xi y\in\Z
           \text{ for every real row }\xi\text{ with }
           \xi L\in\Z^m\big\}.
\end{equation}
We recall a proof so that the role of the integers is explicit.

Every closed subgroup $H$ of $\R^d$ is a vector subspace
plus a discrete lattice in a complementary subspace. Indeed
choose a maximal vector subspace $W$ contained in $H$.
Since $W\subseteq H$, orthogonal projection gives
$H=W\oplus(H\cap W^\perp)$. If the second group had nonzero
members $z_j\to0$, take a convergent subsequence of
$z_j/\|z_j\|$ with limit $v$. Integer multiples of $z_j$
then approximate every real multiple of $v$ by rounding.
Closedness would put this additional line in $H$.
Consequently the second group is discrete. Choose from it a
basis of its real span. Subtracting integral combinations of
this basis puts every element in a compact parallelepiped,
which intersects the closed discrete group in a finite set.
Thus it is a finite extension of the lattice on that basis,
and is itself a lattice by integer basis reduction.

A point outside $H$ either has a component outside the span
of $H$, or violates an integer coordinate in a lattice basis
after projecting off $W$. In either case some real linear
functional is integer-valued on $H$ and fails to take an
integer at that point. For $H=\overline{L\Z^m}$, being
integer-valued on $H$ is equivalent by continuity to
$\xi L\in\Z^m$. This proves \eqref{eq:realdual}.

\begin{prop}\label{prop:real}
Choose a basis of $D$ and put its rows into an integer matrix
$T$ of size $\tau$ by $m$. There is an integer right inverse
$S$ of $T$, and
\[
           H=\coprod_{k\in\Z^\tau}(L S k+V),\qquad
           \overline{L U}=V,\qquad
           \dim_\R V=\rank_\R L-\tau .
\]
These translates are the connected components, and their
index $k$ is a continuous function on $H$ with values in the
discrete group $\Z^\tau$.
\end{prop}
\begin{proof}
The lattice $D$ is saturated as the intersection of an integer
lattice with a real vector subspace. A basis extends to an
integral basis of all rows, which gives $S$. Choose a real
matrix $B$ with $B L=T$. Formula~\eqref{eq:realdual} first
forces $y\in\im L$, since all scalar multiples of a row
annihilating $L$ occur there. For $y=Lx$ the remaining
conditions are exactly $Tx\in\Z^\tau$. This is also $By$,
so the index is continuous. Subtract $S T x$ from $x$ to
obtain the component formula. In a sequence $L n_j\to v$
with $v\in V$ the integers $T n_j$ are eventually zero, so
$L U$ is dense in $V$. Finally $\ker L\subseteq\ker T$,
which gives the dimension formula. The fibres are connected
affine spaces over $\R$ and the index set is discrete.
\end{proof}

\section{A product decomposition with compact fibres}

For $P\ne\varnothing$ write
\[
   K_P=\prod_{p\in P}(\Z_p^\times)^d,\qquad
   \psi:\Z^m\to K_P,\quad n\longmapsto (g^n)_{p\in P}.
\]
Use the trivial compact group for empty $P$. On the real
factor take coordinatewise logarithms.

\begin{thm}\label{th:mix}
The closure of the simultaneous image $n\mapsto(Ln,\psi(n))$
equals
\begin{equation}\label{eq:realproduct}
 \coprod_{k\in\Z^\tau}
       (LSk+V)\times
           \big(\psi(Sk)\,\overline{\psi(U)}\big).
\end{equation}
In particular, on the real identity component the two
factors vary independently.
\end{thm}
\begin{proof}
Any convergent sequence has eventually constant real index
$k$ by Proposition~\ref{prop:real}. After subtracting $Sk$
from its exponents it takes values in $U$, proving one
inclusion. To prove the reverse inclusion it suffices to work
at $k=0$. Prescribe an open neighborhood in $V$ and a
finite congruence neighborhood meeting $\overline{\psi(U)}$.
The latter is attained by an element $u_0\in U$. The other
exponents in $U$ with the same congruences form $u_0+U'$ for
a finite-index subgroup $U'\subseteq U$. Choose $a>0$ with
$aU\subseteq U'$. Since $aV=V$ and $LU$ is dense in $V$,
the real products from $u_0+U'$ are dense in $V$ in logarithmic
coordinates. Thus every such product neighborhood is hit.
\end{proof}

Compactness of the finite factors is used here through their
basis of open subgroups of finite index. The argument gives
the same product formula for any homomorphism of $\Z^m$ into
a profinite group, including an infinite product of finite
local factors. The rational rank calculation below uses
finiteness of $P$.

\begin{ex}
For a generator $2$ and any finite set $P$ of odd primes,
$D=\Z$, $\tau=1$ and $U=0$. The real logarithm already
determines the exponent. At every allowed real value the
finite-place fibre is a singleton, even though the analytic
closure at each individual prime has dimension one.

For the two generators $2,3$ in one coordinate and
$P\cap\{2,3\}=\varnothing$, rational independence of their
real logarithms gives $D=0$. Now the closure is the product
of the whole positive real axis with the simultaneous
finite closure. There can still be torsion restrictions
between the finite factors.
\end{ex}

\section{Rational membership and rank}

Write $C_{\infty,P}$ for the positive rational tuples whose
diagonal images lie in the closure of $\Gamma$ at the real
place and at $P$. Let $\Gamma_0$ be the subgroup generated
by exponents in $U$. For $\Gamma_0$ use the construction of
Chapter~\ref{sec:rational}, with its own support, and denote
the corresponding spaces by $W_0(X),E_0,\mathcal S_0$.
Put $r_0=\dim W_0(X)$, $e_0=\dim_\Q E_0$ and
$t_0=\dim_\Q\mathcal S_0$. Let $B_0$ be the formal rational
group of \eqref{eq:formal} for $\Gamma_0$ with the unit
restrictions at $P$. Set
\[
        C_0=\begin{cases}
             C_P(\Gamma_0) & P\ne\varnothing,\\
             B_0 & P=\varnothing.
             \end{cases}
\]

\begin{thm}\label{th:realrank}
Assume $(\nH_\infty)$ and $(\nH_p)$ for $p\in P$. Then
$D,U,S$ are computable and
\[
 \begin{aligned}
       C_{\infty,P}
          &=\{g^{S k}:k\in\Z^\tau\}\ \times\ C_0,\\
       r_0&=\rho-\tau .
 \end{aligned}
\]
The first equality is an internal direct product. Rational
membership and the finite-rank alternative are decidable.
If $e_0>0$ this group has infinite rank. Otherwise it is
finitely generated with computable generators and
\begin{equation}\label{eq:realrank}
        \rank_\Z C_{\infty,P}=\tau+t_0
            \le \tau+\binom{\rho-\tau+1}{2}.
\end{equation}
In the finite case $r_0=1$ is impossible.
\end{thm}

\begin{proof}
Replace the real logarithms by prime indeterminates in $L$,
obtaining $M(X)$. The real rank equals the generic rank by
$(\nH_\infty)$. For a rational row $\lambda$ the augmented
$(\rho+1)$-minors testing inclusion of $\lambda$ in the
row span are homogeneous of degree $\rho$ if they use that
row. Thus the rational rows in the actual and generic row
spans agree. They are computed by coefficient comparison,
and their integral lattice by Smith reduction. This computes
$T,S,U$. The same rank argument on a basis of $U$ gives
$r_0=\dim V=\rho-\tau$.

We explain how to extract the index $k$ for a rational target
without deciding equality of arbitrary real numbers. Write
its formal prime column $Y$ using all old and fresh prime
variables. The condition
\[
                       Y\in\im M(X)
\]
over the enlarged rational function field is equivalent to
$\log_\infty y\in\im L$ by homogeneous augmented minors.
If it fails, the target is excluded. Otherwise choose
$\rho$ rows and columns giving a nonzero minor $\Delta(X)$
of the original matrix, and solve for a coefficient column
$x(X)$ of $Y$ supported on those columns. Specialization at
the real logarithms has nonzero denominator. By Cramer's
rule each entry of $Tx(X)$ is a quotient of homogeneous
polynomials of the same degree, with denominator $\Delta$.
Its real value is an integer $k_i$ precisely when the
numerator equals $k_i\Delta$ identically. This is tested by
comparing a nonzero coefficient of $\Delta$ and checking
the remaining coefficients. For rank zero the image test
alone forces $y=1$.

Consequently a candidate with integral index reduces, after
division by $g^{Sk}$, to a rational tuple $z$ with
$\log_\infty z\in V$. By the augmented-minor argument for
$\Gamma_0$, membership of the real logarithm in $V$ on
rational unit targets is precisely the formal test for $B_0$.
For $P\ne\varnothing$, the finite-place condition after this
translation implies that test by
Theorem~\ref{th:rank}. For $P=\varnothing$ it is the
remaining condition itself. This proves the product formula
using \eqref{eq:realproduct}. The intersection of the two
factors is trivial because their real indices are $k$ and
zero respectively.

The lattice construction of Chapter~\ref{sec:rational}
applies to the second factor. For empty $P$ there is simply
no finite congruence condition. It gives the infinite
alternative, the rank formula and the algorithm. If the rank
is finite and $r_0=1$, then $t_0\le1$. The subgroup
$\Gamma_0$ would be generated by at most one independent
element since it lies in $C_0$, whereas its real logarithms
are dense in a nonzero line by Proposition~\ref{prop:real}.
A cyclic subgroup of a real line is discrete, giving the
contradiction.
\end{proof}

\section{Sharpness, and an irrational plane}

For $r_0\ge2$ the finite bound is attained for every
$\tau\ge0$. Set $d_0=r_0+1$ and choose the primes from the
last construction in Chapter~\ref{sec:rational}, using
arbitrary distinct primes if $P$ is empty. Take \emph{all}
integral skew basis matrices, namely one per unordered pair
of coordinates, as prime exponent matrices for generators.
Their real columns are the vectors
$z_j e_i-z_i e_j$, $i<j$, where $z_i=\log q_i$. Their real
span is $z^\perp$ and their integer span is dense there.

Indeed a row of the column matrix has the form
$(x_i z_j-x_j z_i)_{i<j}$ for some real $x$.
If all its entries $a_{ij}$ are integers, then for every
triple $i<j<k$,
\[
              a_{ij}z_k-a_{ik}z_j+a_{jk}z_i=0 .
\]
Independence of the prime logarithms over $\Q$ forces the
three coefficients to vanish. Every pair belongs to a
triple, so $D=0$ and the density assertion follows. This
uses no transcendence assumption. The formal column space
is $X^\perp$, its constant part is zero, and the skew
lattice already realizes the bound. For $\tau$ additional
coordinates take a single nontrivial positive prime
generator in each separate coordinate outside $P$.
The corresponding logarithm lattice is discrete with rank
$\tau$. This attains \eqref{eq:realrank}. When $r_0=0$ the
discrete construction alone suffices.

A related three-coordinate computation from \cite{realorbit}
illustrates the geometry of the real fibres. Let
$z=(\log2,\log3,\log5)^{\mathsf T}$ and start with the
three skew columns. Adjoin the column $z$ itself. The real
logarithmic closure becomes
\[
                      \coprod_{j\in\Z}(j z+z^\perp).
\]
The skew columns are dense in the plane just proved, while
orthogonal projection onto the line through $z$ gives exactly
$\Z z$. Equivalently the integral rows of the four-column
matrix have only the entry corresponding to the extra column
possibly nonzero, by the same triple calculation. The matrix
has ordinary real rank three. For $P$ disjoint from
$\{2,3,5\}$ the finite fibre at $j$ is the translate of the
finite skew closure by $(2,3,5)^j$, by Theorem~\ref{th:mix}.

In multiplicative coordinates each plane is a surface in
the positive octant given by
\[
                \prod_{i=1}^3 y_i^{z_i}
                           =\exp(j\|z\|^2).
\]
None of these surfaces is semialgebraic over $\R$. To see
this, slice at $y_3=1$. The graph is $y_2=C y_1^\alpha$,
where $C>0$ and $\alpha=-z_1/z_2$ is irrational. A nonempty
semialgebraic graph with empty interior is contained in
the zero set of a nonzero polynomial. Indeed use a finite
Boolean combination of polynomial sign tests, omit zero
polynomials and observe that away from their zero sets
membership is locally constant. The product of the remaining
polynomials vanishes on the graph. Substituting the graph
would then give a nontrivial finite relation among the
functions $x^{a+b\alpha}$ on $x>0$ with distinct exponents.
Divide by the largest power and let $x\to\infty$ to obtain
a contradiction. Thus even the identity component of the
real closure can have a nonalgebraic description while the
underlying exponent and rational membership problems admit
the preceding matrix formulations.

\chapter{Scheduled visits in compact tori}
\label{ch:visits}

A closure calculation decides whether every neighborhood of a
target is visited. Asking whether a specified region is visited
at some admissible time can be different. For instance the
positive powers of $1+p$ at an odd prime accumulate at $1$,
but none equals $1$. We first give a closure test for schedules
and rational point targets. We then give a separate exact
algorithm for semialgebraic regions when the local
multiplicative data have rank at most one. The distinction
between equations and open conditions is crucial.

We use the one-base and multiple-visit problems of
\cite{visits}. The argument for one-base equations below
uses only the two largest terms at a suitable place. No
transcendence or effective Diophantine approximation input
is needed for the one-base algorithm.

\section{Integer schedules}

A Presburger condition uses integer linear equations and
inequalities, congruences with fixed positive moduli, Boolean
operations, and quantification over the integers. We recall
why one can express its solutions effectively as a finite
union of sets
\begin{equation}\label{eq:semi}
              a+\sum_{j=1}^{m}\mathbb N v_j,\qquad
              a,v_j\in\Z^r,\quad \mathbb N=\{0,1,\ldots\}.
\end{equation}
The periods may have negative entries. When the input times
are required to be nonnegative this is simply imposed as
part of the condition.

First eliminate an existential variable $x$ from a conjunction
of literals. Negations are removed by splitting into cases,
including the finitely many other residue classes for a
negated congruence. Treat equalities as pairs of weak
inequalities. Take a common positive multiple $l$ of the
absolute values of all nonzero coefficients of $x$ and
replace $x$ by the variable $y=lx$, imposing divisibility by
$l$. In each literal multiply by the corresponding positive
factor so the coefficient of $y$ becomes $1$ or $-1$.
For a congruence multiply the modulus by the same factor.
The conditions involving $y$ are now upper and lower bounds
by integral linear forms and tests of its residues.
Split into possible residues of $y$ modulo the least common
multiple $m'$ of the new moduli, taking $m'=1$ if needed.
The congruences become conditions on the parameters.
If there is a lower bound, choose by a finite case split a
largest one $b$. Check the candidates $b,\ldots,b+m'-1$
for the required residue and the upper bounds. The least
permitted $y\ge b$ is among them, and if any larger value
works then that least value works as well. Without lower
bounds every permitted residue has representatives below
all the upper bounds. This eliminates the variable.
Disjunctive normal form and negation give full elimination
and hence decidability.

To obtain \eqref{eq:semi}, write the quantifier-free formula
as a disjunction of systems of integral linear constraints.
Use slack variables for inequalities and extra integral
variables for congruences. Replace unrestricted integers by
differences of nonnegative integers. It suffices to treat
$Ax=b$ on $\mathbb N^n$ and then project linearly. A subset
of $\mathbb N^n$ has finitely many minimal elements under
componentwise order. Indeed an infinite sequence has an
infinite nondecreasing subsequence in the first coordinate,
then one also nondecreasing in the second, and so on. This
excludes infinite antichains. Each solution of $Ax=b$ is
a minimal one plus a solution of $Ax=0$ in $\mathbb N^n$.
The latter solutions are generated by the finitely many
minimal nonzero ones by induction on the coordinate sum.
These lists are computable by enumerating elements until
the condition that every relevant solution dominates one
listed element holds. This is a Presburger sentence decidable
by the preceding elimination. The empty solution set and the
zero period monoid cause no difficulty.

\begin{lem}\label{lem:dense}
In a compact metrizable group the closure of the nonnegative
powers of an element contains all its integer powers. For a
homomorphism $\varphi:\Z^r\to K$ into such a group, the
closure of the image of \eqref{eq:semi} is
\[
                \varphi(a)\,
                \overline{\langle\varphi(v_j)\rangle_j}.
\]
\end{lem}
\begin{proof}
Choose a convergent subsequence of positive powers with
indices increasing and successive gaps tending to infinity.
The powers with these gaps as exponents converge to the
identity, so subtracting a fixed integer from the gaps
approximates any negative power. Apply this separately to
each of the finitely many commuting elements and use
continuity of multiplication. The reverse inclusion follows
from containments.
\end{proof}

For a rational torus orbit $\varphi(n)=\prod_i g_i^{n_i}$
with the compactness assumptions of
Chapter~\ref{sec:rational}, the closure of the image of an
arbitrary Presburger schedule is thus a finite union of
translates of subgroup closures. Under $(\nH_p)$ at the
chosen primes, membership of a positive rational target in
this closure is decidable, by dividing by the finitely many
translations and using Theorem~\ref{th:rank}. This applies
without a rank bound on the array of logarithms. In
particular it decides whether, for every requested tuple of
finite precisions, there is an admissible time vector meeting
the corresponding target congruences. The order of these
quantifiers permits the time vector to depend on the
precisions.

\section{Equations in one base}

Let $w$ be a nonzero algebraic number of infinite
multiplicative order, $c_1,\ldots,c_s$ nonzero algebraic
numbers and $\lambda_j$ integral linear forms on $\Z^r$.
Consider
\begin{equation}\label{eq:onebase}
                  \sum_{j=1}^s c_j w^{\lambda_j(n)}=0.
\end{equation}
Constants in the exponents can be absorbed into the $c_j$.

\begin{lem}\label{lem:onebase}
The set of integer solutions of \eqref{eq:onebase} is a
computable finite union of cosets of subgroups of $\Z^r$.
\end{lem}
\begin{proof}
In a number field containing the data, some absolute value
satisfies $|w|>1$. Otherwise the product formula would give
absolute value one everywhere. Then all positive powers
would be algebraic integers with all conjugates bounded by
one and degree bounded by the field degree. Finiteness of
their possible minimal polynomials would imply torsion.
One can find the place by factoring the principal ideal and
approximating the conjugates, looking for a strict inequality.

Proceed by induction on the number of terms. Zero terms give
the entire domain and one nonzero term gives the empty set.
When $s\ge2$, find an integer $D>0$ with
\[
             |w|^D \min_j |c_j|>\sum_j |c_j|.
\]
A strict certificate suffices, so this search is effective
also at an archimedean place. At any solution choose indices
$i,j$ of the two largest exponents, breaking ties arbitrarily.
If $\lambda_i(n)-\lambda_j(n)\ge D$, the term at $i$ has
absolute value exceeding the sum of the remaining absolute
values. Thus some ordered pair satisfies
$\lambda_i(n)-\lambda_j(n)=a$ for $0\le a<D$.
For every pair and every such $a$, impose that linear equation
and combine the two terms into
\[
                      (c_i w^a+c_j)w^{\lambda_j(n)} .
\]
Discard a zero coefficient if necessary. Apply induction to
the shorter equation. Intersect its solution cosets with the
linear equation by integer linear algebra and take the union
over the finite choices. It is unnecessary to impose that the
chosen terms are the largest in these recursive calls.
Every resulting solution satisfies the original equation,
because the combination was exact on its linear constraint.
Conversely every original solution enters some branch by
the gap estimate.
\end{proof}

The induction also handles coincident exponents and negative
times. For example $2^{n_1}+2^{n_2}=2^{n_3}$ has precisely
the line $n_1=n_2$, $n_3=n_1+1$ of integer solutions.
Indeed if $n_1<n_2$ then after division by $2^{n_1}$ the
left side is an odd integer larger than one and cannot be
a power of two. The case $n_2<n_1$ is symmetric. Thus such
a motion can hit a hypersurface along an entire arithmetic
family even when typical integer exponent tuples miss it.

\section{An exact local decision procedure}

A semialgebraic condition over $\Q_p$ here means a first-order
condition in the field language with algebraic parameters
specified by equations and isolating balls. Such parameters
can be named in a sentence over $\Q_p$ by their unique
defining conditions. We use decidability of the field theory
and elimination in the language with power predicates
\cite[\S3]{belair}. One can obtain effective elimination also
by enumerating quantifier-free formulas in that language and
using decidability to test equivalence. For the finitely many
named algebraic parameters, approximations and equality tests
are performed in a common number field with the specified
local embedding. It can be found by adjoining them and
identifying the chosen embedding by their isolating balls.

Fix a finite set $P$ of primes. At each place choose
algebraic units $u_{p1},\dots,u_{ps_p}\in\Q_p^\times$
whose generated group modulo torsion has rank at most one.
Take any finite list of integral affine expressions
$\lambda_{pi}(n)$ in common integer times $n\in\Z^r$.
The specified tuples at $p$ have entries
\[
                  u_{pi}^{\lambda_{pi}(n)}.
\]
Letters may repeat. Permit different lists and semialgebraic
conditions at different primes. An arbitrary Presburger
schedule on the times is imposed simultaneously.

\begin{thm}\label{th:orbit}
There is an unconditional algorithm deciding if any time
tuple in the schedule satisfies all the local conditions.
It handles $p=2$. The algorithm also decides whether there
are infinitely many such time tuples.
\end{thm}
\begin{proof}
First separate torsion and shrink into principal units at
each $p$ by taking a common power $h$ divisible by $p-1$ at
odd primes and by two at $2$. Split $n$ into residue vectors
modulo $h$, writing it as $a+h k$. The finite constant
factors are now algebraic parameters. The group generated
by the $u_{pi}^h$ inside $1+p^{b_p}\Z_p$ is torsion-free.
When nontrivial, a single generator $w_p$ and integer
exponents for the powered bases are obtained by the
multiplicative relation calculation of
Chapter~\ref{sec:effective} and Smith reduction. It is
important to choose an actual generator in this group.
An arbitrary root taken in a larger field need not be in
the principal units of $\Q_p$. If the group is trivial,
the conditions at that place are tests on constants.

Eliminate local quantifiers with the powers first treated
as ordinary free variables. Split into branches according
to which tested polynomials vanish. Away from zero the
predicate of being an $l$th power is both open and closed in
$\Q_p^\times$. Indeed it is a subgroup containing an open
neighborhood of one by Hensel's lemma, so its cosets are
open too. Thus each branch is a conjunction of polynomial
equations and an open semialgebraic condition in the free
entries. Negated polynomial equalities are open conditions
as well. Any valuation-ring tests on nonzero values are
locally constant, with the zero cases already separated. At zero the truth value of each power test can be
resolved in advance. There are only finitely many branches
across all places.

After substitution every polynomial equality becomes an
equation of the form \eqref{eq:onebase} at its own place.
Zero as an algebraic number is equivalent to zero in the
chosen completion. Apply Lemma~\ref{lem:onebase} and
intersect the resulting coset conditions with the schedule.
Write the remaining integer set as a finite union of
\eqref{eq:semi}. For a fixed piece the tuples at $p$ now
take the form
\[
        \left(d_{pi}\prod_{j=1}^m
                    (w_p^{t_j})^{e_{pij}}\right)_i,
                \qquad t_j\in\mathbb N,
\]
with fixed nonzero algebraic $d_{pi}$ and integral $e_{pij}$.
All equalities on the piece are already satisfied.

The closure of the possible arrays $(w_p^{t_j})_{p,j}$
is precisely
\[
             \prod_{p}\big(1+p^{v_p(w_p-1)}\Z_p\big)^m,
\]
using only nontrivial places in the product. Indeed
$w_p^t=\exp_p(t\log_p w_p)$ for $t\in\Z_p$ maps onto this
principal-unit group because $v_p(\log_p w_p)=v_p(w_p-1)$.
Nonnegative integers are simultaneously dense in the
product of the $\Z_p$ by the Chinese remainder theorem.
The inverse images of the remaining open conditions are
open under the displayed monomial maps. Consequently the
conditions hold for some integer parameters precisely when
they hold somewhere in this product. This is a finite
collection of independent existential field tests, one at
each nontrivial place, with the unit neighborhoods expressed
by valuation bounds. Decidability follows.

For infinitude retain only pieces with at least one nonzero
period vector $v_j$. On a successful piece, the open
conditions still hold in a whole product of sufficiently
small residue neighborhoods of a successful parameter
tuple. Increasing its $j$th parameter by arbitrary positive
multiples of a common modulus keeps all conditions and gives
infinitely many distinct times. Pieces with only zero periods
are singletons. This proves the second assertion.
\end{proof}

In the one-time case the proof supplies an infinite arithmetic
progression of visits whenever the visits are infinite. It
does not assert eventual periodicity of every successful set.
The local formulas can quantify a common starting point for
a finite list of visits. For example take a matrix
diagonalizable over $\Q_p$ with algebraic unit eigenvalues
of rank at most one modulo torsion. Entries of its powers
are linear combinations of powers of those eigenvalues with
algebraic coefficients after choosing an algebraic eigenbasis.
The formula
\[
             \exists y\in S_p\quad
                   \bigwedge_i M_p^{n_i}y\in T_{pi}
\]
is therefore admissible for semialgebraic $S_p,T_{pi}$
and scheduled nonnegative times. For distinct primes the
witnesses are local. The argument does not require or produce
a single global rational starting point. Also, infinitude of
times satisfying an existential formula permits different
witnesses at different times.

\section{A determinant detected by visit frequency}

Even for two unit bases an exact visit condition can detect
a product of logarithms. Let $b=b_p$ be the initial precision
from Chapter~\ref{ch:finite}. Choose rational
$u_1,u_2,a,c\in1+p^b\Z_p$ with
$v_p(u_i-1)=b$, and define
\[
 \begin{aligned}
      A&=\frac{\log_p a}{\log_p u_1},&
      B&=\frac{\log_p c}{\log_p u_2},\\
      \Delta&=\log_p a\,\log_p u_2-\log_p c\,\log_p u_1 .
 \end{aligned}
\]
In particular $A,B\in\Z_p$. Consider nonnegative times
with
\[
                      |u_1^n-a|_p<|u_2^n-c|_p .
\]
By the logarithm isometry this is $v_p(n-A)>v_p(n-B)$.
If $\Delta=0$ the inequality never holds. If $\Delta\ne0$
put $k=v_p(A-B)=v_p(\Delta)-2b$. Then the times are exactly
\begin{equation}\label{eq:times}
                         n\equiv A\pmod{p^{k+1}}.
\end{equation}
For if $v_p(n-A)>k$, then $v_p(n-B)=k$. Conversely a
strict inequality implies that the valuation of
$(n-B)-(n-A)$ is the smaller of the two valuations, hence
equals $k$. The natural density is $p^{-k-1}$. For a finite
set of such tests at distinct primes the simultaneous density
is zero if any determinant vanishes and the product of the
positive densities otherwise, by the Chinese remainder
theorem.

For positive rational data the determinant is a homogeneous
quadratic in formal prime logarithms. Under $(\nH_p)$
one can decide which branch occurs, and in the nonzero
branch the valuation and the residue in \eqref{eq:times}
are computed by approximation. A certificate of nonvanishing
at finite precision suffices unconditionally on a particular
instance. For example at $p=5$ take $u_1=6,u_2=11,a=16,c=21$.
Then $A\equiv3$ and $B\equiv2$ modulo five by dividing
the first nonzero logarithm coefficients. The times are
precisely $3$ modulo five. The same determinant is the
two-column minor of the generator array
$(a,c),(u_1,u_2)$. Thus the analytic rank test for a
two-generator subgroup can govern the frequency of visits
of a single cyclic orbit to an open region.

\chapter{Zariski closures of local neighborhoods}
\label{ch:zariski}

There are two orders in which to take closures. Starting
with a cyclic tuple, we first took its Zariski closure to
obtain bounds on analytic dimension. Here we first restrict
the points to a small analytic neighborhood and then ask
for their Zariski closure. This is the local question of
Mazur as stated in \cite[Question~5.7]{pasten} for one place
and in \cite[Question~1.4]{ps} for finitely many places.
We treat the full rational point sets in two geometric
classes from \cite{localnote}. For a specified subgroup of
a torus we can also read the answer directly from the real
and finite decompositions above.

Let $X$ be a variety over a number field $K$ and
$S$ a nonempty set of places. Equip
$X_S=\prod_{v\in S}X(K_v)$ with the product topology.
For $D\subseteq X(K)$ put
\[
 \mathcal W_S(D,x)
       =\bigcap_{U\ni x}\overline{D\cap U}^{\,\mathrm{Zar}},
                           \qquad x\in X_S ,
\]
where $U$ ranges over open neighborhoods, points are
embedded diagonally and Zariski closure is taken over $K$.
The set is empty exactly outside the topological closure
of $D$. Since the Zariski topology is Noetherian and the
neighborhoods are directed under reverse inclusion, there
is for each $x$ a single neighborhood realizing the
intersection. This observation gives no uniform finite
list as $x$ varies.

\section{A compact group argument}

\begin{lem}\label{lem:compactdense}
Let $\Gamma$ be a Zariski-dense subgroup of a connected
algebraic group $B/K$. Assume its image in $B_S$ has compact
closure $H$. Then every nonempty relatively open subset of
the image of $\Gamma$ is Zariski dense in $B$.
\end{lem}
\begin{proof}
Choose an element of the subset and translate back to
reduce to $\Gamma\cap U$, where $U$ is an open neighborhood
of the identity in $H$. For every $h\in H$, the open set
$hU^{-1}$ meets $\Gamma$. Thus the translates of $U$ by
elements of $\Gamma$ cover $H$, and finitely many suffice
by compactness. Intersect with $\Gamma$. If $\Gamma\cap U$
had proper Zariski closure, the finitely many corresponding
translates of that closure would cover $B$ by density.
This contradicts irreducibility of the connected algebraic
group.
\end{proof}

For a subgroup of a possibly disconnected commutative
algebraic group with compact local closure, take the
connected component $B$ of its Zariski closure. The subgroup
$\Gamma\cap B$ has finite index and is Zariski dense in $B$
because $B$ is open and closed in that algebraic closure.
Write $\Gamma$ as the disjoint union of its finitely many
cosets $D_i$ of $\Gamma\cap B$. Then
\[
              \mathcal W_S(\Gamma,x)
                 =\bigcup_{i:\ x\in\overline{D_i}^{\,S}}
                    \overline{D_i}^{\,\mathrm{Zar}} .
\]
Here $\overline{D_i}^{\,S}$ denotes topological closure.
Indeed, each included coset meets every neighborhood in a
Zariski-dense subset of its algebraic coset by the lemma.
Each excluded coset can be removed by one neighborhood.
In this subgroup situation distinct algebraic cosets are
disjoint even locally. The union formulation will also apply
to intersecting subvarieties below.

If $\Gamma$ is finitely generated, the tangent space of $B$
is computable by adding the images of the tuple Lie space
under the coordinate projections. This is the case
$U=\Q^m$ of Chapter~\ref{sec:tangent}. On a positive rational
torus subgroup the algebraic closure is connected, since
every torsion value of a character on positive rational data
is one. Thus at a collection of compact places the value
of $\mathcal W_S$ is constant and nonempty on the entire
analytic closure. This does not force the analytic dimension
to equal the dimension of $B$. For example the skew triple
has full three-dimensional Zariski closure by the span of
the images of the skew matrices, and local dimension two.

\section{When compactness fails}

For this section let $K=\Q$, $X=\Gm^d$ and let $\Gamma$ be
finitely generated by positive rational tuples. Take a finite
set $P$ of finite places, now allowing nonunit coordinates.
Optionally include the real place. Suppose the resulting
set $S$ is nonempty. Put
\[
      \nu:\Gamma\longrightarrow\bigoplus_{p\in P}\Z^d,
       \qquad g\longmapsto (v_p(g_i))_{p,i},\qquad
      \Gamma'=\ker\nu.
\]
With no real place set $\Gamma_0=\Gamma'$. With a real place
apply Proposition~\ref{prop:real} to $\Gamma'$ and take
$\Gamma_0$ to be the subgroup of real index zero. Let $B_0$
be its Zariski closure, a connected subtorus.

\begin{thm}\label{th:localtor}
For $x$ in the local closure of $\Gamma$ there is a unique
coset $g\Gamma_0$ whose local closure contains $x$, and
\[
                       \mathcal W_S(\Gamma,x)=g B_0 .
\]
The range is finite exactly when $\Gamma\subseteq B_0$.
The subtorus and this finiteness test are computable with
no additional hypothesis if the real place is absent, and
under $(\nH_\infty)$ if it is present.
\end{thm}
\begin{proof}
Valuations are continuous into a discrete group. At a point
of the closure the valuation vector therefore equals one
arising from $\Gamma$, and fixing it restricts $\Gamma$ to
one coset of $\Gamma'$. Translate to that subgroup. If
the real place is present, the real component of a local
limit is positive because it lies in $\R^\times$ in each
coordinate. Its index from Proposition~\ref{prop:real}
is locally constant on the closure. This restricts us further
to a unique coset of $\Gamma_0$. These restrictions hold on
a neighborhood of the given point relative to the local
closure.

With finite places alone Lemma~\ref{lem:compactdense} gives
the conclusion. In the real case write $V$ for the real
logarithmic vector space of $\Gamma_0$. Fix a product
neighborhood of the translated point meeting $\Gamma_0$,
and shrink the finite neighborhoods to congruence conditions
about one such member. The permitted elements in $\Gamma_0$
are a coset of a subgroup of finite index. Their real
logarithms remain dense in $V$ as in Theorem~\ref{th:mix}.
A Laurent polynomial vanishing on these elements subject to
the real neighborhood must vanish on the coordinatewise
exponential of a nonempty relatively open subset of $V$ by
continuity. Its restriction after exponentiation is real
analytic on the whole vector space and therefore vanishes
everywhere. This last assertion follows also by restricting
to a line from an interior point to any specified point and
using the one-variable identity theorem. Hence the
polynomial vanishes on $\Gamma_0$ and on $B_0$. Translating
back proves the formula.

All cosets $g B_0$ with $g\in\Gamma$ occur, by taking $x=g$.
There are finitely many if and only if the image of $\Gamma$
modulo $B_0$ is finite. Since a positive rational number of
finite order is one, testing the defining characters of
$B_0$ shows that this is equivalent to $\Gamma\subseteq B_0$.
Compute the valuation kernel by integer linear algebra and,
when needed, the real index kernel by
Theorem~\ref{th:realrank}. Prime exponents of generators of
$\Gamma_0$ determine all annihilating characters and hence
$B_0$.
\end{proof}

For powers of $2$ at $2$, the local closure is discrete and
$\mathcal W_S$ runs through infinitely many points. For the
four-column example of Chapter~\ref{ch:real} at the real
place, the real index is unbounded but $B_0=\Gm^3$, since
the three skew columns already have full algebraic closure.
Thus every component gives the same algebraic answer.
These are statements about specified subgroups. Replacing
such a subgroup by all rational points can change the
answer completely, as weak approximation for $\Gm$ shows.

\begin{cor}
For the same finite set of places, write $C_S(\Gamma)$
for the positive rational tuples in the simultaneous
closure. Choose a group section $\sigma$ of $\nu$ on
$\nu(\Gamma)$ by lifting a lattice basis. Then
\[
             C_S(\Gamma)=
                  \sigma(\nu(\Gamma))\times C_S(\Gamma').
\]
Consequently nonunit inputs for positive rational split
tori reduce to the preceding membership and rank algorithms
with the same hypotheses.
\end{cor}
\begin{proof}
Matching the valuation vector is necessary and fixes a
coset of $\Gamma'$. Divide by its chosen lift. The remaining
condition is exactly membership in $C_S(\Gamma')$. The
intersection is trivial by the valuation map.
\end{proof}

\section{Subvarieties of abelian varieties}

Take $X\subseteq A$ closed, where $A$ is an abelian variety
over a number field. Now $D=X(K)$. We use the classical
Mordell--Lang theorem for abelian varieties over number
fields \cite{faltml,mazur}, together with finite generation of
$A(K)$. Each geometric irreducible component of the Zariski
closure of $X(K)$ is a translate of an abelian subvariety.

\begin{thm}
There is a finite list $Y_i=a_i+B_i\subseteq X$, with
$a_i\in A(K)$ and $B_i$ abelian over $K$ having Zariski-dense
$K$-points, such that for every nonempty set of places $S$,
\[
        \mathcal W_S(X(K),x)=
                   \bigcup_{i:\ x\in\overline{Y_i(K)}^{\,S}}Y_i .
\]
In particular a single finite list of constituents suffices
for all $S$, even infinite ones.
\end{thm}
\begin{proof}
Take the components just described. Removing the other
components from one of them gives a nonempty open subset
of the total closure. It contains a rational point $a_i$
and the rational points in it are dense in that component.
Global Galois fixes $a_i$ and permutes the components, so
it fixes the unique component containing $a_i$. The component
descends to $K$, as does its translate $B_i=Y_i-a_i$.
Then $X(K)=\bigcup_i Y_i(K)$ and $B_i(K)$ is dense in
$B_i$. Each $B_i(K_v)$ is compact by properness over a
local field. The product, including any infinite product,
is compact. Lemma~\ref{lem:compactdense} applied after
translation now gives the required neighborhood density
in every included component. Intersect finitely many
excluding neighborhoods for the others.
\end{proof}

This finite-range assertion concerns existence of the list.
Our algorithm for the Lie algebra of a specified cyclic
closure does not by itself produce the Mordell--Lang
decomposition of an arbitrary $X(K)$.

\section{Curves and simultaneous recurrence}

Let $C$ be a smooth projective geometrically integral curve
with infinitely many $K$-points. By the curve theorem of
Faltings \cite{falt}, its genus is zero or one. In genus
zero it is isomorphic to $\mathbf P^1$ since there is a
rational point. Weak approximation supplies infinitely
many rational points in every basic product neighborhood
meeting the diagonal. Indeed there are only finitely many
local constraints in such a neighborhood, and a local
open set at one place contains infinitely many disjoint
nonempty open subsets. In genus one choose a rational
origin and apply Lemma~\ref{lem:compactdense}. In either
case every nonempty relatively open part of $C(K)$ in the
product topology is Zariski dense. Proper closed subsets
of an integral curve are finite.

For a general projective variety of dimension at most one,
work with its reduction. Remove the finitely many isolated
components, component intersections and nonsmooth points
of the integral curve components. A component with no
smooth rational point contributes nothing outside this
finite set. The normalization of any remaining component
is a smooth projective geometrically integral curve. Indeed
it has a rational point and its geometric components are
disjoint and permuted transitively, forcing only one.
Enlarge the finite exceptional set by the images of the
rational points of the normalizations having finitely
many rational points. On the complement each remaining
component identifies with an open part of its normalization.
By the smooth case, every neighborhood meeting the rational
points of such a part meets a Zariski-dense subset of its
component. Thus the value of $\mathcal W_S$ is the union of
those components for which $x$ is in the local closure of
the remaining rational part, together with any exceptional
rational point equal to $x$. The finite list is independent
of $S$. In particular, at a singular point one uses the
closure of the smooth rational part, which need not contain
every rational singular point.

\begin{cor}\label{cor:rec}
Let $X$ be a smooth projective geometrically integral curve
or an abelian variety over a number field $K$, with
$X(K)$ Zariski dense. Let $f:U\to Y$ be dominant from a
nonempty open of $X$ to a positive-dimensional integral
projective variety. For every $P\in U(K)$ there is an
effective Cartier divisor $D$ on $Y$ containing $f(P)$
and a sequence $P_j\in U(K)$ such that the $f(P_j)$ are
distinct, avoid $\operatorname{supp}D$ and tend to $f(P)$
at every place.
\end{cor}
\begin{proof}
A $K$-hyperplane in a projective embedding through $f(P)$
and not containing $Y$ cuts out such a divisor. There is a
countable descending neighborhood basis at $P$ in the
product over all places, by countability of places and
metrizability of each local space. In its $j$th member
choose a rational point in $U$ outside $f^{-1}(\operatorname{supp}
D)$ and outside all fibres above earlier chosen image points.
This is possible by the density proved above and dominance.
Continuity in each factor gives the convergence.
\end{proof}

A local Weil function for $D$ tends to positive infinity
along this sequence at each place, by its expression near
$f(P)$ as minus the logarithm of the absolute value of a
local equation up to a bounded term. This gives the indicated
source cases of Pasten's approximation problem
\cite[Conjecture~5.24]{pasten}. For an integral projective
curve with dense rational points one can first choose $P$
in the smooth part and pass to the normalization.

\section{A restriction on Diophantine presentations}

Suppose $T\subseteq K$ is the image of $V(K)$ under a
regular map to the affine line, where $V$ has dimension at
most one. Then there is a finite $T_0\subseteq T$ such that
each $t\in T\setminus T_0$ is approached at all places
simultaneously by one sequence of pairwise distinct elements
of $T\setminus\{t\}$. Indeed take smooth projective models
of the curve components on their dense smooth opens.
The exceptional loci, components of dimension zero,
components with finite rational part and constant maps
contribute finitely many values. Apply Corollary~\ref{cor:rec}
to any remaining witness, with target the projective line
and divisor the point $t$.

In particular an infinite subset locally discrete at even
one place admits no such presentation. For example this
excludes presentations of the integers in the rationals by
witness varieties of dimension at most one, by discreteness
at the real place. It gives no exclusion in higher dimensions.

There is also an archimedean constraint on the shape of
the closure. Fix a real embedding of $K$. In genus zero the
rational points of the smooth model are dense in its real
locus. For a genus-one model with infinitely many rational
points, its real Lie group has finitely many components
and its identity component is a circle. The intersection
with that circle is an infinite subgroup, hence dense in
it by the classification of closed subgroups of a line
applied to the universal cover. The real closure is therefore
a union of connected components. These components are
semialgebraic over the real algebraic numbers by real
algebraic cell decomposition. Restricting to the open where
our morphism is defined preserves density relative to that
open. Continuous images of the dense subsets have the same
closures as the images of these open parts. Real
quantifier elimination makes the latter images and their
closures semialgebraic over the real algebraic numbers.
Adding the finite exceptional values, the real closure of
$T$ is a finite union of closed intervals, possibly unbounded,
and singletons, with every finite endpoint algebraic.
Thus a lower rational cut with a transcendental endpoint
cannot have such a presentation. These restrictions use
neither a conjecture about real exponentiation nor any
effective height bound for rational points on high-genus
curves.

\chapter{Scope of the conclusions}

The algorithm over $\Q$ separates two difficulties in the
dimension question. The comparison between $\rho$ and $b$ is
a question about a computable rational matrix space. The
comparison between $a_p$ and $\rho$ concerns a particular
logarithm vector in that space. In particular a negative
answer to equality with $b$ can be certified whenever
$\rho<b$, and a positive one can always be certified if true.
The case $a_p<\rho=b$ is outside these two procedures.
For split tori the universal absence of such an exceptional
case would already imply $(\nH_p)$ by the sparse construction.

The classification of rational points used a different
operation on the same exponent data, taking all linear
columns lying in the generic column span. It required
homogeneous identities even for fresh primes outside the
original support. A certificate of generic rank for the
original tuple alone does not justify that step. For
non-affine groups the algebraic-logarithm hypothesis used
here gives no general independence assertion about the
abelian logarithms. The computable upper bounds and the
linear-subspace criterion continue to apply there.

\section{The boundary case at rank one}

It is useful to locate one precise obstacle to improving
the weak inequality $b\le2a_p$ to strict inequality for
positive analytic rank. Fix $p$ and consider the following
special case of the four exponentials problem. Whenever a
nonzero two by two matrix of logarithms of positive rational
$p$-units has rank one, it has a nonzero rational left or
right null vector. This is a restricted assertion about
logarithms. It also follows from $(\nH_p)$ by the strict
generic inequality.

\begin{prop}
The restricted assertion is equivalent to $b=1$ for every
positive rational split torus instance with $a_p=1$, with
no restriction on the ambient dimension or number of
generators.
\end{prop}
\begin{proof}
For a two by two matrix of such logarithms, a rational
left or right null vector is a common null vector on
the indicated side of all the prime exponent matrices by
linear independence of prime logarithms. Conversely a
common null vector specializes to a rational null vector.
For a nonzero two by two coefficient space, the condition
$b=1$ means exactly that such a vector exists. Indeed a
shrunk line is a common right kernel line, while a shrunk
whole domain has its entire image in a line and thus gives
a common left null vector. Consequently the assertion
for all torus instances implies the restricted matrix
assertion by reading any such matrix as two generator
columns.

Conversely suppose $a_p=1$ and $b\ne1$. By
Theorem~\ref{th:main} one would have $b=2$. Restrict the
coefficient matrices to two rows and columns by
Lemma~\ref{lem:square}. Their specialization has rank
at most one, and cannot be zero by rational independence
of the prime logarithms. The restricted assertion would
give a common rational null vector, contradicting full
noncommutative rank on the restriction.
\end{proof}

For connection with the exponential formulation, write a
rank-one logarithm matrix as $(x_i y_j)_{i,j=1}^2$ over
$\Q_p$. If necessary multiply all entries by a common
positive integer to enter the exponential domain and kill
the local torsion of the original units. Then the four
exponentials are algebraic. A rational dependence of the
$x_i$ or of the $y_j$ is precisely the indicated null
vector. Thus the full $p$-adic four exponentials assertion
would suffice here. No converse for arbitrary algebraic
exponential values is invoked.

\section*{Source notes}
The starting arguments were supplied in five MathProofs notes
\cite{mp}, supplemented by \cite{graphs,realorbit,visits,localnote}. We have combined their proofs and separated the
hypotheses needed for different identifications of ranks.
The comparisons using square restriction and
Waldschmidt--Masser, the analysis of additive blocks, the
simultaneous submodularity assertion, and the refinements
concerning finite support and the algebraic bound of $C_P$
are included with proofs here. The number-field descent uses
averaged dimensions, and the mixed-place calculation separates
the discrete real index before imposing finite congruences.
The three OpenAI preprints below
are cited for statements taken as hypotheses only.

\appendix
\chapter{Reproducible finite checks}
\label{app:code}

The following three listings form a single Python 3.10 or
later script. They require only the standard library. Run it
with assertions enabled. The expected output is the line
\texttt{All finite checks passed.} The calculations provide
independent checks of small examples. In particular, none
attempts to test algebraic independence numerically.

\section{Free and commutative potentials}

Use vertices $0,\ldots,d-1$ and edges
$(i,j,(q,n),(r,k))$ with the conventions of
Chapter~\ref{ch:graph}. Prime names are positive integers and
negative names denote inverse letters. Exponents are nonzero
signed integers and endpoints are distinct. A vertex in
\texttt{marks} has a single-coordinate generator. We record
one potential per vertex by depth-first traversal. Comparing
reduced words checks free consistency. The dictionaries
after deleting zero entries check consistency after
abelianization. We compare the rational gains exactly, even
in a block touching many denominators.

{\footnotesize\begin{verbatim}
from fractions import Fraction

def append(w, a):
    if w and w[-1] == -a:
        return w[:-1]
    return w + (a,)

def step(state, label, target):
    c, w = state
    q, n = label
    r, k = target
    return -c * Fraction(n, k), append(append(w, q), -r)

def abelian(w):
    counts = {}
    for a in w:
        q = abs(a)
        counts[q] = counts.get(q, 0) + (1 if a > 0 else -1)
    return {q:n for q,n in counts.items() if n}

def ranks(d, edges, marks=()):
    adj = [[] for i in range(d)]
    for i, j, left, right in edges:
        adj[i].append((j, left, right))
        adj[j].append((i, right, left))
    b = rho = 0
    seen = {}
    for root in range(d):
        if root in seen:
            continue
        seen[root] = (Fraction(1), ())
        todo = [root]
        v = 0
        free = comm = True
        while todo:
            i = todo.pop()
            v += 1
            if i in marks:
                free = comm = False
            for j, left, right in adj[i]:
                c, w = step(seen[i], left, right)
                if j not in seen:
                    todo.append(j)
                    seen[j] = (c, w)
                e, u = seen[j]
                if c != e or w != u:
                    free = False
                if c != e or abelian(w) != abelian(u):
                    comm = False
        b += v - int(free)
        rho += v - int(comm)
    return b, rho

def cycle(dep, arr, sign):
    d = len(dep)
    return [(i, (i+1) % d, (dep[i], sign), (arr[i], 1))
            for i in range(d)]

square = cycle([2,3,5,7], [5,7,2,3], 1)
triangle = cycle([2,3,5], [5,2,3], -1)
assert ranks(4, square) == (4,3)
assert ranks(4, square, {2}) == (4,4)
assert ranks(3, triangle) == (3,2)
assert ranks(3, triangle[:-1]) == (2,2)
assert ranks(6, []) == (0,0)
\end{verbatim}}

For the triangle and square the gap is detected in both
directions. The last edge added to a tree can leave the
commutative rank unchanged while raising the noncommutative
rank. With a mark both ranks become full. The tests also
include a forest and a graph with no columns at all.
The algorithm stores each reached word in reduced form.
On traversing a tree edge in reverse its contribution
cancels exactly. Once a comparison has failed, the
corresponding flag remains false through the rest of that
component.

\section{A brute-force congruence comparison}

First compute the order of $2$ modulo products of prime
powers by ordinary modular multiplication. This checks
both the constant index for the pair $(3,5)$ and the first
delayed factor for $(3,7)$ in Chapter~\ref{ch:finite}.
Then enumerate additive lattice images in unequal precision
quotients. The loop over multiples of each new column is
valid because the exponent of the whole target group divides
the largest coordinate modulus. Removing duplicate images
at each step gives exactly the subgroup generated by the
columns processed so far, by induction.

{\footnotesize\begin{verbatim}
from math import gcd, lcm

def order(a, m):
    assert m > 1 and gcd(a, m) == 1
    t, x = 1, a % m
    while x != 1:
        x = x*a % m
        t += 1
    return t

for j in range(1,5):
    for k in range(1,5):
        m = 3**j
        n = 5**k
        assert order(2,m*n) == 4*3**(j-1)*5**(k-1)
        n = 7**k
        u = order(2,m)
        v = order(2,n)
        assert order(2,m*n) == lcm(u,v)
        index = u*v // order(2,m*n)
        assert index == (1 if j == 1 else 3)

def image(A, p, n):
    d = len(A)
    mod = [p**t for t in n]
    L = {(0,)*d}
    for a in zip(*A):
        cur = set()
        for k in range(max(mod)):
            for x in L:
                y = tuple((x[i]+k*a[i]) % mod[i]
                          for i in range(d))
                cur.add(y)
        L = cur
    return len(L)

for p in (2,3):
    for k in (0,1,2,4):
        A = [[1,0],[1,p**k]]
        for i in range(4):
            for j in range(4):
                F = max(i, j, i+j-k)
                assert image(A, p, [i,j]) == p**F
\end{verbatim}}

The matrix in the second test has the two one-row costs
zero and the joint cost $k$. The expected exponent is
therefore $\max(i,j,i+j-k)$, including the cases where a
modulus is one. Enumeration is intentionally limited to
small quotients. Its cost grows with the size of the finite
image, even when the determinant calculation needs only a
few integers.

\section{Checking an open target}

In the final example of Chapter~\ref{ch:visits}, for every
time one of the two differences has valuation exactly one
or both have valuation one. This follows from the distinct
residues $A,B$ modulo five. Thus precision $5^2$ suffices
for the strict comparison at all times. A gcd with $5^N$
represents the valuation truncated at $N$ by the corresponding
power of five, including at zero. The script checks several
full periods at five precisions, including the initial
precision where the comparison cannot yet be made.

{\footnotesize\begin{verbatim}
def valmod(u, m):
    u %= m
    if not u:
        return m
    return gcd(u,m)

for N in (1,2,3,4,5):
    m = 5**N
    for n in range(125):
        d1 = valmod(pow(6,n,m)-16, m)
        d2 = valmod(pow(11,n,m)-21, m)
        if N >= 2:
            assert (d1 > d2) == (n % 5 == 3)
        else:
            assert d1 == d2 == 5

print("All finite checks passed.")
\end{verbatim}}

The finite comparison avoids dividing by a logarithm.
The proof that the predicted residue class works for all
times uses the nonvanishing of the determinant at the first
distinguishing precision, as in \eqref{eq:times}.

\backmatter
\fancyhead[R]{}
\cleardoublepage
\phantomsection

\end{document}